\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,left=27mm,right=27mm,top=26mm,bottom=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{tgpagella}

\usepackage{amsmath,amssymb,amsthm}
\usepackage[protrusion=true,expansion=false]{microtype}
\usepackage{needspace,setspace,enumitem}
\usepackage[dvipsnames]{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,
 urlcolor=MidnightBlue,bookmarksnumbered=true,hyperfootnotes=false]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Secants, Twists and Retract Rationality of Cubic Hypersurfaces},
 pdfauthor={Nuno Filipe Cardoso},pdfsubject={Retractions and twists of smooth cubic hypersurfaces},
 pdfkeywords={Cubic hypersurface, retract rationality, R-equivalence, twist, equivariant retraction, rational curve, decomposition of the diagonal, Fermat cubic, Klein cubic}}
\setlist{itemsep=2pt,topsep=4pt,parsep=0pt}
\allowdisplaybreaks[2]
\makeatletter
\renewcommand\subsubsection{\@startsection{subsubsection}{3}{\z@}%
  {-3.25ex\@plus -1ex\@minus -.2ex}%
  {-\fontdimen2\font}%
  {\normalfont\normalsize\bfseries}}
\makeatother
\newtheorem{theorem}{Theorem}[subsection]

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{question}[theorem]{Question}
\newcommand{\introprooftarget}{}
\newcommand{\linkintroto}[1]{\def\introprooftarget{proof:#1}}
\newtheoremstyle{introstatement}{\topsep}{\topsep}{\itshape}{}%
  {\bfseries}{.}{.5em}%
  {\thmname{#1}\thmnumber{ \hyperlink{\introprooftarget}{#2}}\thmnote{ \textnormal{(#3)}}}
\theoremstyle{introstatement}
\newtheorem{introtheorem}{Theorem}[section]
\newtheorem{introproposition}[introtheorem]{Proposition}

\makeatletter
\newenvironment{mainproof}[2]
  {\begin{proof}[\normalfont\itshape\Hy@raisedlink{\hypertarget{proof:#2}{}}Proof of #1~\ref{#2}]}
  {\end{proof}}
\makeatother
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}

\newcommand{\C}{\mathbf C}

\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}

\newcommand{\PP}{\mathbf P}
\newcommand{\OO}{\mathcal O}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\GL}{\operatorname{GL}}

\newcommand{\Hom}{\operatorname{Hom}}

\numberwithin{equation}{subsection}
\renewcommand{\theequation}{\ifnum\value{subsection}>0 \thesubsection\else\thesection\fi.\arabic{equation}}
\newcommand{\CH}{\operatorname{CH}}
\newcommand{\twist}[1]{{}^{#1}\!}
\title{\shortstack[c]{Secants, Twists and Retract Rationality\\of Cubic Hypersurfaces}}
\author{Nuno Filipe Cardoso}
\date{}

\begin{document}
\maketitle
\begingroup
\renewcommand{\thefootnote}{}
\endgroup
\begin{abstract}
For smooth cubic hypersurfaces of dimension at least two over any field, retract rationality, universal $R$-triviality and the existence of an ambient retraction are equivalent. Over $\C$ we prove retract rationality for cubics of dimension at least three with a ternary summand and for a four-dimensional locus of cubic threefolds with an order-three symmetry and rational quotient, including Fermat and Klein. We characterize equivariant retractions by twists. The Klein threefold has an equivariant integral decomposition of the diagonal exactly for subgroups of odd order. We construct a geometrically rational cubic fourfold over $\C((s))((t))$ with one $R$-class over every algebraic extension, which becomes retract rational precisely over finite extensions of degree divisible by three.
\end{abstract}
\pagestyle{plain}
\setcounter{tocdepth}{1}
\bookmarksetup{depth=2}
\begingroup
\normalsize
\setstretch{1.035}
\setlength{\parskip}{0pt}
\hypersetup{linktoc=page}
\makeatletter
\renewcommand{\l@section}{\@dottedtocline{1}{0pt}{1.5em}}
\makeatother
\tableofcontents
\endgroup

\section{Introduction}

Every smooth complex cubic threefold is irrational by the theorem of
Clemens and Griffiths \cite{CG}. Engel, de Gaay Fortman and
Schreieder \cite[Corollary~1.4]{EGS} showed that a very general
one fails even to be retract rational. Yet Tschinkel and Zhang
\cite[Theorem~1.3]{TZ} have constructed stably rational smooth cubic
hypersurfaces over $\Q$ in every dimension at least three.
We prove that the Fermat and Klein threefolds are retract rational
over~$\C$. Whether either threefold is stably rational over~$\C$
remains open.

\Needspace{8\baselineskip}
We begin with a criterion for retract rationality of smooth cubics over a
field $k$. Recall that a $k$-variety $X$ is \emph{retract rational} if
there are nonempty open subsets $U\subset X$ and $V\subset\mathbf A^N_k$
and morphisms $U\to V\to U$ whose composite is the identity.

For a proper variety $X$ and an extension $L/k$, two points of $X(L)$ are \emph{directly
$R$-equivalent} if a morphism $\PP^1_L\to X_L$ takes $0$ and $1$
to them. Write $\sim_R$ for the equivalence relation this generates.
We call $X$ \emph{universally $R$-trivial} if $X(L)/R$ is a singleton
for every field extension $L/k$. A point $o\in X(k)$ gives a
constant point $o_L\in X(L)$. We call $X$ \emph{universally
$\CH_0$-trivial} if $\deg\colon\CH_0(X_L)\to\Z$ is an isomorphism
for every extension $L/k$.

\linkintroto{thm:criterion}
\begin{introtheorem}\label{thm:criterion}
Let $X\subset\PP^{n+1}_k$ be a smooth cubic hypersurface of dimension
$n\geq2$ over a field $k$, and let $\eta\in X(k(X))$ be its generic
point. The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $X$ is retract rational over $k$.
\item $X$ is universally $R$-trivial.
\item There exists $o\in X(k)$ such that $\eta\sim_R o_{k(X)}$ over $k(X)$.
\item There is a rational map $r\colon\PP^{n+1}_k\dashrightarrow X$ defined at the generic point of $X$ and restricting to the identity on $X$ as a rational map.
\item For every field extension $L/k$, every smooth integral curve $C$
over $L$ and every finite closed subscheme $Z\subset C$, possibly
empty, each $L$-morphism $Z\to X_L$ extends to an $L$-morphism $C\to X_L$.
\end{enumerate}
\end{introtheorem}

We call a map as in \textup{(iv)} an \emph{ambient retraction}.
Write $a*b$ for the third point on a secant $ab$. To pass from
\textup{(iii)} to \textup{(iv)}, we first use $a*(a*b)=b$ to
combine two consecutive rational curves (Lemma~\ref{lem:join}).
Repeating this over the infinite field $k(X)$ gives a single curve
from $o$ to $\eta$.

Projection from $o$ makes $k(X)/k(\PP^n)$ separable quadratic.
On the generic line $\ell$ through $o$ the residual points over
$k(X)$ are $p=\eta$ and its conjugate $\bar p$. Parametrize the
curve by $f\colon\ell_{k(X)}\to X_{k(X)}$ with $f(p)=o$ and
$f(\bar p)=p$. Then $f*\bar f$ fixes both points, since
$o*\bar p=p$ and $o*p=\bar p$. By symmetry it descends to $\ell$,
giving the retraction.

Condition \textup{(iii)} also shows that in a smooth family of
cubics over a discrete valuation ring, retract rationality passes
from the generic to the special fibre (Corollary~\ref{cor:specialization}).
In the moduli space of smooth complex cubic threefolds the retract
rational locus is a countable union of proper closed subsets
(Corollary~\ref{cor:moduli}).

\Needspace{12\baselineskip}
Even for a geometrically rational cubic, testing \textup{(ii)}
on all algebraic extensions and their purely transcendental
extensions does not suffice. In the following example one can
detect the failure over the function field of a plane cubic.

\linkintroto{thm:fourfold}
\begin{introtheorem}\label{thm:fourfold}
Over $K=\C((s))((t))$ consider the smooth cubic fourfold
\[
       X\colon\quad x_0^3+x_1^3+x_2^3+su^3+tv^3+st w^3=0 .
\]
Let $E\subset X$ be the plane cubic $u=v=w=0$, with generic point
$P$ and flex $o=[1:-1:0:0:0:0]$. The fourfold $X$ is geometrically
rational. For every algebraic extension $L/K$ one has
\[
           X(L)/R=\{*\},\qquad
           \deg\colon\CH_0(X_L)\xrightarrow{\ \sim\ }\Z .
\]
Both conclusions persist after adjoining any set of independent
variables to $L$. Yet $[P]-[o]$ has order three in $\CH_0(X_{K(E)})$.

For finite $L/K$, the fourfold $X_L$ is retract rational if and only
if $3\mid[L:K]$. The same criterion holds for universal $R$-triviality
and for universal $\CH_0$-triviality.
\end{introtheorem}

\Needspace{5\baselineskip}
The fields $K(z)$ and $K(E)$ both have transcendence degree one
over $K$. What distinguishes them here is division by three on $E$.
Every $K(z)$-point of $E$ comes from $E(K)$ and is divisible by
three, whereas the generic point of $E$ admits no such division
over $K(E)$. In \S\ref{sec:laurent} we show how to detect this
distinction on $X$ itself.

\subsubsection{Relation with earlier work.}
For the secant operation and $R$-equivalence on cubics see Manin
\cite{Manin}. Over finite and local fields the question of a single
$R$-class over the ground field has been studied by Swinnerton-Dyer
\cite{SD}, Madore \cite{Madore} and Koll\'ar \cite{KollarSpec,KollarCurves}.
For smooth proper varieties with a rational point, Kahn and Sujatha
\cite[Theorem~8.5.1]{KS} give the generic point criterion for
$R$-triviality over separable extensions. See Hotchkiss
and Stapleton \cite[Lemma~8.1]{HS} for arbitrary extensions. In
characteristic zero Kahn and Sujatha \cite[Question~8.5.3]{KS}
ask whether, for a smooth projective universally $R$-trivial
variety, the generic point can be joined to a rational point
by a single rational curve over its function field. For smooth cubics of dimension at least two,
Lemma~\ref{lem:join} gives this for any two endpoints over an
infinite field.

Schreieder \cite[Lemma~2.1]{SchNorm} proves
$\textup{(i)}\Rightarrow\textup{(iv)}$ in any projective embedding.
For semisimple simply connected groups over infinite fields,
Sawant \cite[Theorem~1]{Sawant} proves
$\textup{(i)}\Leftrightarrow\textup{(ii)}$, extending the isotropic
absolutely almost simple case of Gille
\cite[Th\'eor\`emes~5.9 and~7.2]{Gille}.
For cubics the decisive implication of Theorem~\ref{thm:criterion}
is \textup{(iii)}$\Rightarrow$\textup{(iv)}, which turns a chain
over the function field into a retraction of the given ambient
projective space.

\Needspace{9\baselineskip}
\subsection*{Cubic hypersurfaces with symmetries}
\addcontentsline{toc}{subsection}{Cubic hypersurfaces with symmetries}

The Fermat threefold is one of the cubics for which
Colliot-Th\'el\`ene proved universal $\CH_0$-triviality.
Schreieder singled it out in connection with stable rationality
\cite[after Question~11.1]{SchSurvey}. In \cite[Example~2.3.4]{Cardoso}
we joined its generic point to a complex point by six rational
curves over the function field. This now gives an ambient retraction
over $\C$. The symmetries of the equation yield one over $\Q$
and lead to the following general result.

\linkintroto{thm:ternary}
\begin{introtheorem}\label{thm:ternary}
Let $X$ be a smooth cubic hypersurface over a field $k$ of characteristic
different from three, with equation
\[
            f(u_0,u_1,u_2)+G(v_1,\ldots,v_m)=0,\qquad m\geq 2 .
\]
Fix a primitive cube root of unity $\zeta\in\bar k$ and put
$L=k(\zeta)$. Suppose that $G$ has a nontrivial zero over $L$ and
that in suitable linear coordinates over $L$ the form $f$ is a
nonzero scalar multiple of a Hesse form
\[
             u_0^3+u_1^3+u_2^3-3\lambda u_0u_1u_2,\qquad \lambda\in L .
\]
Then $X$ is retract rational over $k$. In particular, every smooth
cubic of the displayed form $f+G=0$ over $\C$ is retract rational.
The Fermat cubic of every dimension at least three, odd or even,
is retract rational over every field of characteristic different
from three.
\end{introtheorem}

Let $\sigma$ multiply the ternary block by $\zeta$ and fix the
other coordinates. The orbit of $\eta$ is collinear. Reflections
with centres on $f=0$ join two of its points by rational curves
over $L(X)$. If $[L:k]=2$, the points $\sigma\eta,\sigma^2\eta$
are conjugate over $k(X)$ and their chord has third point $\eta$.
This gives a descent formula for any sum of two cubic forms in
disjoint variables (Proposition~\ref{prop:cyclotomic}).

Over $\C$, Colliot-Th\'el\`ene \cite[Theorem~3.8]{CT} proved
universal $\CH_0$-triviality for sums of cubic forms in disjoint
blocks of at most three variables. In dimension at least three
Theorem~\ref{thm:ternary} applies to this whole class. We may
take any ternary block for $f$, since at least two variables
remain and $G$ has a projective zero. If there is no ternary block,
smoothness gives three distinct roots for each binary block.
A linear change of variables makes each such block a sum of two
cubes. After rescaling the remaining variables we obtain the
Fermat cubic.
For Fermat cubics over fields of characteristic zero see also
\cite{CTcomp}. Theorem~\ref{thm:ternary} and
Corollary~\ref{cor:diagonal} give an integral decomposition of the
diagonal for any smooth complex cubic of the form $f+G=0$
in dimension at least three.

\Needspace{9\baselineskip}
When the orbit of $\eta$ spans a plane, the equation can have
mixed terms. We use a second construction in this case.

\linkintroto{thm:symmetry}
\begin{introtheorem}\label{thm:symmetry}
Let $X\subset\PP^{n+1}_{\C}$ be a smooth cubic hypersurface of
dimension $n\geq3$. Let $\sigma$ be a linear transformation of order
three preserving the defining form of $X$. Suppose that all three
eigenvalues occur and that one has multiplicity two. Then $X$ is retract
rational, with an ambient retraction commuting with $\sigma$,
and $X/\langle\sigma\rangle$ is rational.

In dimension three these cubics form a four-dimensional locus in
moduli containing the Fermat threefold and the Klein cubic
\[
                  \sum_{i\in\Z/5\Z} x_i^2x_{i+1}=0 .
\]
\end{introtheorem}

The chord joining $\sigma\eta$ to $\sigma^2\eta$ meets $X$ again
at a point $d_0$ of $T_\eta X$. Varying the tangent $\eta d_0$
joins $d_0$ to a constant point. To reach $\eta$ we construct a
second plane cubic on which the three points above the orbit
are collinear. The pencil through the point above $\eta$ supplies
the missing rational curve. The same construction computes the
invariant field. Only one eigenspace needs to be two-dimensional,
so the argument also covers multiplicities such as $(3,3,2)$
(Theorem~\ref{thm:blocks}).

In dimension three the multiplicities are $(2,2,1)$ in some order.
The resulting locus contains all the complex threefolds of
Theorem~\ref{thm:ternary}. Of the two stably rational threefolds
of Tschinkel and Zhang compared in Proposition~\ref{prop:comparison},
only the first belongs to this locus over $\C$. Neither is isomorphic
to the Fermat or the Klein cubic.

For a smooth complex cubic threefold $X$, Voisin
\cite[Theorems~1.7 and~4.5]{Voisin} identifies universal
$\CH_0$-triviality with algebraicity of the minimal class
$\theta^4/4!$ on the intermediate Jacobian $J(X)$. She establishes
this property on a countable union of proper subvarieties of
codimension at most three in moduli. For the Klein cubic it also
follows from the description of $J(X)$ as a product of elliptic
curves and the integral Hodge conjecture for one-cycles on such
products \cite{BdGF,Rou}. On the whole four-dimensional locus
we can go in the other direction. Our retractions give the
algebraicity of the minimal class
and hence the integral Hodge conjecture for one-cycles on $J(X)$
(Corollary~\ref{cor:minimal}).

Does universal $\CH_0$-triviality imply retract rationality for
smooth complex cubic threefolds? By Theorem~\ref{thm:criterion}
this asks whether universal $\CH_0$-triviality implies universal
$R$-triviality for these cubics. In \cite[Theorem~1.1]{Cardoso}
we showed that this implication fails in general, even for smooth
projective rationally connected threefolds over $\C$.
For a related question over $\C(t)$, see the
explicit twist of the Klein threefold after Question~\ref{q:klein}.

\Needspace{8\baselineskip}
\subsection*{Equivariance and degree}
\addcontentsline{toc}{subsection}{Equivariance and degree}

Can we choose a retraction that commutes with a given group $G$
of symmetries? Following Duncan and Reichstein \cite{DR}, we
consider twisted forms. For a $G$-torsor $T$ over $L/k$ write
$\twist{T}X$ for the twist of $X_L$ by $T$.

For finite groups over an algebraically closed field of characteristic
zero, Kresch and Tschinkel \cite[Theorem~2.5]{KT} test unirationality
or stable rationality of all twists on a generic twist. For retract
rationality this test has a geometric interpretation.

\linkintroto{thm:equivariant}
\begin{introtheorem}\label{thm:equivariant}
Let a finite \'etale group scheme $G$ over $k$ act linearly on
a finite-dimensional vector space $W$ over $k$,
preserving a geometrically integral closed subvariety
$X\subset P=\PP(W)$ of positive dimension. Suppose the action on $X$
is generically free. Let $T_{\mathrm{gen}}=\operatorname{Spec}k(P)$
be the generic torsor of $P$ over $k(P)^G$. The following conditions
are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There is a $G$-equivariant ambient retraction $P\dashrightarrow X$,
defined at the generic point of $X$ and restricting to the identity
on $X$ as a rational map.
\item For every extension $L/k$ and every $G$-torsor $T$ over $L$,
the twist $\twist{T}X$ is retract rational over $L$.
\item The twist $\twist{T_{\mathrm{gen}}}X$ is retract rational over $k(P)^G$.
\end{enumerate}
If $X$ is a smooth cubic hypersurface of dimension at least two,
one may replace retract rationality in \textup{(ii)} and \textup{(iii)}
by universal $R$-triviality.
\end{introtheorem}

Twisting preserves the hypotheses on the equations of both families
(Proposition~\ref{prop:equivariance}). This gives the equivariance in
Theorem~\ref{thm:symmetry}.

Of two actions of $(\Z/3)^2$ on the Fermat threefold, one admits
an equivariant retraction. For the other every proper subgroup
admits one, but the full group has no fixed point on the threefold
and hence admits none (Proposition~\ref{prop:fermatactions}).

The fourfold of Theorem~\ref{thm:fourfold} is a $(\Z/3)^2$-twist
of the Fermat fourfold. The same failure occurs here even though
the group fixes an elliptic curve pointwise. Corollary~\ref{cor:fixedcube} gives such
actions of $(\Z/3)^r$ on rational Fermat cubics for every $r\geq2$.

Over $K(\sqrt[3]{st})$ and $K(\sqrt[3]{s/t})$ the fourfold is
retract rational, yet every surface on it has degree divisible by
three. To decide whether the degree criterion of
Theorem~\ref{thm:fourfold} also holds for stable rationality, it
suffices to treat these two fields
(Propositions~\ref{prop:surfaces} and~\ref{prop:twotwists}).

On the Klein threefold a retraction can commute with any prescribed
element of order three, and none commutes with an involution.
An $H$-equivariant integral decomposition of the diagonal exists
precisely for subgroups $H$ of odd order (Theorem~\ref{thm:parity}).
The retraction question remains open for orders $5$, $11$ and $55$.

The degree of an ambient retraction is the common degree of its
homogeneous coordinates after cancellation of common factors.

\linkintroto{prop:bounds}
\begin{introproposition}\label{prop:bounds}
Every ambient retraction of $\PP^4_\C$ onto a smooth cubic threefold
has degree at least six. The Fermat threefold admits an ambient
retraction of degree at most $67$ over $\Q(\zeta)$ and one of degree
at most $268$ over $\Q$, where $\zeta$ is a primitive cube root of unity.
\end{introproposition}

We prove these bounds in Appendix~\ref{sec:degree}.

\Needspace{10\baselineskip}
\section{From a rational chain to an ambient retraction}\label{sec:criterion}

Throughout this section $X$ is a smooth cubic of dimension
$n\geq2$ over $k$, with generic point $\eta$ and function field
$K=k(X)$. Over a field extension $L/k$ we call a morphism
$f\colon\PP^1_L\to X_L$ with two distinct marked $L$-points on
the source a \emph{link}. The images of the marked points are
its endpoints. The degree of the link is $\deg f^*\OO_X(1)$.
We allow constant links. Links are \emph{consecutive} if the
final endpoint of each is the initial endpoint of the next.

\Needspace{8\baselineskip}
\subsection{Combining links by secants}\label{subsec:combine}

A line meets $X$ properly if it cuts out a divisor of degree three.
For distinct points $x,y\in X$ whose line meets $X$ properly,
write $x*y$ for the third point, counted with multiplicity.
If $F$ defines $X$ and $P_F(x,y)=dF_x(y)$, then
\[
             F(sx+ty)=st\bigl(sP_F(x,y)+tP_F(y,x)\bigr).
\]
Thus $x*y$ is represented by the vector of bidegree $(2,2)$
\begin{equation}\label{eq:secant}
             S_F(x,y)=P_F(y,x)x-P_F(x,y)y .
\end{equation}

For rational maps $f,g$ to $X$ from the same integral variety we
write $f*g$ for the map $t\mapsto f(t)*g(t)$ whenever the right
side is defined at the generic point.

\begin{lemma}\label{lem:secant}
Let $X$ be a smooth cubic hypersurface of dimension $n\geq1$
over a field $L$ and let $x\in X(L)$. Projection from $x$ is
separable of degree two. The points $y$ for which $xy$ meets $X$
in three distinct points form a dense open set $U_x\subset X$.
On this set $\tau_x(y)=x*y$ is an involution.
\end{lemma}
\begin{proof}
Choose coordinates with $x=[1:0:\cdots:0]$ and write the equation as
\[
                F(t,z)=t^2\ell(z)+tQ(z)+G(z)=0 .
\]
Here $\ell\ne0$ by smoothness. The quadratic is irreducible
over the function field of the space of directions since $X$
is integral. It can be inseparable only if the characteristic
is two and $Q=0$ \cite[Lemma~18]{Kollar}. Then
$\partial F/\partial t$ vanishes identically, and the other
$n+1$ partial derivatives have a common geometric zero in
$\PP^{n+1}$. Euler's identity places this zero on $X$, contrary
to smoothness.
Thus a general line through $x$ meets $X$ in two further distinct
points, and the secant formula interchanges them on $U_x$.
\end{proof}

We now use $n\geq2$. If $L$ is infinite and $X(L)\ne\varnothing$,
then $X(L)$ is Zariski dense by
Koll\'ar's unirationality theorem \cite[Theorem~1]{Kollar}.

\Needspace{7\baselineskip}
\begin{lemma}\label{lem:join}
Let $L/k$ be an extension with $L$ infinite. Three consecutive
links over $L$ of degrees $d_1,d_2,d_3$ can be replaced by one
of degree at most $4(d_1+2d_2+d_3)$ with the same outer endpoints.
For two links of degrees $d_1,d_2$ the bound is $4(d_1+d_2)$.
In particular, direct $R$-equivalence is transitive.
\end{lemma}
\begin{proof}
Write $a_0,a_1,a_2,a_3$ for the successive points of the chain.
Parametrize the links on the same $\PP^1_L$ with marked points
$0,1$, reversing the middle link, so that
\[
           x\colon a_0\to a_1,\qquad y\colon a_2\to a_1,\qquad
           z\colon a_2\to a_3 .
\]
At $0$ we have $y=z$, and at $1$ we have $x=y$. This suggests
using the operation
\[
           M(x,y,z)=(x*(y*u))*(z*u)
\]
with $u\in X(L)$. Wherever defined, it satisfies the Mal'tsev
identities $M(x,y,y)=x$ and $M(y,y,z)=z$. The first applies the
involution with centre $y*u$ twice. In the second, $y*(y*u)=u$
and $u*(z*u)=z$.

Choose $u\in U_{a_1}\cap U_{a_2}\cap U_{a_3}$ with
$\tau_{a_2}(u)\in U_{a_0}$. Density and the birationality of
$\tau_{a_2}$ ensure that such a point exists. All the indicated secants are then
defined at both marked points. By properness $M(x,y,z)$ extends
to a link from $a_0$ to $a_3$.

The secant formula \eqref{eq:secant} has bidegree $(2,2)$, so the
degree is at most $2\bigl(2(d_1+2d_2)+2d_3\bigr)=4(d_1+2d_2+d_3)$.
The two-link bound follows by inserting a constant link in the middle.
\end{proof}

\Needspace{8\baselineskip}
\subsection{Descent on the generic line}\label{subsec:ambient}

We use a descent construction due to Koll\'ar
\cite[\S9.1]{KollarCurves}. On a separable double cover, the
secant of a map to $X$ and its conjugate is invariant under
the involution. If the secant is defined at the generic point,
it therefore descends as a rational map. Here the cover comes
from a quadratic field extension. In \S\ref{sec:pairofpoints} it
will come from projecting a plane cubic from one of its points.

\begin{mainproof}{Theorem}{thm:criterion}
We prove the implications in the order
\[
 \textup{(iii)}\Rightarrow\textup{(iv)}\Rightarrow\textup{(i)}
 \Rightarrow\textup{(v)}\Rightarrow\textup{(ii)}\Rightarrow\textup{(iii)} .
\]
Assume \textup{(iii)} with $o\in X(k)$ and project from $o$ to
$\PP^n$. Put $L_0=k(\PP^n)$ and let $\ell$ be the generic line
through $o$, defined over $L_0$. Its intersection with $X$ consists
of $o$ and a closed point $Z_0=\operatorname{Spec}K$.
By Lemma~\ref{lem:secant}, $K/L_0$ is separable quadratic.

Since $\ell\setminus\{o\}$ is the generic fibre of this
projection, we have
\[
          L_0(\ell)=k(\PP^{n+1}),\qquad
          \OO_{\ell,Z_0}=\OO_{\PP^{n+1},\eta}.
\]
Thus a map $\ell\to X_{L_0}$ fixing $Z_0$ gives precisely the
rational map we seek, defined at $\eta$ and fixing it.

Over $K$ the point $Z_0$ splits into $p=\eta$ and its conjugate
$\bar p$. Since $K$ is infinite, Lemma~\ref{lem:join} gives a
single link from $o$ to $p$. Identify its source with $\ell_K$
so that $f(p)=o$ and $f(\bar p)=p$.

\Needspace{7\baselineskip}
The conjugate link satisfies $\bar f(t)=\overline{f(\bar t)}$.
Since $o*\bar p=p$ and $o*p=\bar p$, we obtain
\[
 \begin{array}{c|cc}
          &p&\bar p\\ \hline
    f     &o&p\\
    \bar f&\bar p&o\\
    f*\bar f&p&\bar p
 \end{array}
\]
The three points of $\ell_K\cap X_K$ are distinct, so the secant
is defined in both columns. By symmetry it descends to $\ell$
and extends by properness. This proves \textup{(iv)}.

For \textup{(iv)} $\Rightarrow$ \textup{(i)}, take an affine
chart $B$ containing $\eta$ and put $U=X\cap B\cap\operatorname{Dom}(r)$.
Then $U\hookrightarrow B\cap r^{-1}(U)\xrightarrow{r}U$ is a
retraction through an open subset of $B$.

Retract rationality is preserved by field extension, so
Proposition~\ref{prop:interpolation} below gives
\textup{(i)} $\Rightarrow$ \textup{(v)}.

For \textup{(v)} $\Rightarrow$ \textup{(ii)}, fix $L/k$ and take $C=\PP^1_L$.
With $Z=\varnothing$ we obtain a morphism to $X_L$, hence an
$L$-point by evaluation at $0$. With $Z=\{0,1\}$ we can prescribe
any two $L$-points as endpoints of a link. Finally, applying
\textup{(ii)} first over $k$ and then over $K$ gives \textup{(iii)}.
\end{mainproof}

\Needspace{11\baselineskip}
\subsection{Weak approximation and interpolation}\label{subsec:interpolation}

Saltman observed that smooth retract rational varieties over number
fields satisfy weak approximation \cite[\S1.7]{Wittenberg}.
Over an arbitrary field, \v{C}esnavi\v{c}ius \cite[Theorem~2.5]{Ces}
uses approximation at $0$ and $1$ on $\mathbf A^1$ to prove that
any two rational points on such a variety are directly $R$-equivalent.
For $\textup{(i)}\Rightarrow\textup{(v)}$ in Theorem~\ref{thm:criterion}
we apply weak approximation over the function field of a smooth curve
to prescribe finitely many jets. Properness extends the resulting
map to the whole curve.

\begin{lemma}\label{lem:approx}
Let $Y$ be a smooth retract rational variety over a field $F$ and let
$F_1,\ldots,F_s$ be the completions of $F$ at finitely many pairwise
inequivalent nontrivial discrete valuations, with $s\geq1$.
Then $Y(F)$ is dense in $\prod_j Y(F_j)$.
\end{lemma}
\begin{proof}
Choose nonempty opens $U\subset Y$, $V\subset\mathbf A^N_F$ and
a retraction $U\xrightarrow{i}V\xrightarrow{r}U$.
For each $j$, $U(F_j)$ is dense in $Y(F_j)$ for the valuation topology
(see Gille \cite[Lemma~2.1.3 and Remark~2.1.4]{GilleApprox}).
Indeed, around
any point of $Y(F_j)$ an \'etale chart is a local homeomorphism
on $F_j$-points by Hensel's lemma. The image of the complement
of $U$ in this chart has smaller dimension, whereas every
open ball in the target is Zariski dense.

We may thus start with $y_j\in U(F_j)$. Weak approximation in
affine space gives a point of $\mathbf A^N(F)$ arbitrarily close
to the $i(y_j)$. A sufficiently close point lies in $V(F)$ and
its image under $r$ approximates all the $y_j$.
\end{proof}

\begin{corollary}\label{cor:reductions}
Suppose $Y$ in Lemma~\ref{lem:approx} has smooth proper models
$\mathcal Y_j$ over the valuation rings $A_j$ with uniformizers
$\pi_j$. For $n_j\geq1$ reduction gives a surjection
\[
       Y(F)\longrightarrow\prod_j\mathcal Y_j(A_j/(\pi_j^{n_j})).
\]
\end{corollary}
\begin{proof}
The lifts of each jet form a nonempty open set in
$\mathcal Y_j(\widehat A_j)=Y(F_j)$ by smoothness and properness.
By Lemma~\ref{lem:approx} their product contains a diagonal $F$-point.
\end{proof}

\begin{proposition}\label{prop:interpolation}
Let $Y$ be a smooth proper retract rational variety over a field $L$. Let $C$ be a smooth integral curve over $L$ and $Z\subset C$ a finite closed subscheme, possibly empty. Every $L$-morphism $Z\to Y$ extends to an $L$-morphism $C\to Y$.
\end{proposition}

\begin{proof}
If $Z\ne\varnothing$, its ideal at each point $v$ of its support is
$(\pi_v^{n_v})$ in the discrete valuation ring $\OO_{C,v}$. Apply
Corollary~\ref{cor:reductions} over
$L(C)$ to the constant models of $Y$ over these rings. The resulting
rational map has the prescribed jets and extends to $C$ by properness.

If $Z$ is empty we need only an $L$-point of $Y$. To obtain one
even when $L$ is finite, use a retraction $U\to V\to U$ with
$V\subset\mathbf A^N_L$. The generic point of $V$ maps to a
point of $Y$ over $L(t_1,\ldots,t_N)$. Successively specializing
the variables to zero, which is possible by properness, gives
the desired point.
\end{proof}

\Needspace{7\baselineskip}
\subsection{Specialization and the diagonal}\label{subsec:consequences}

Only two points and their $R$-equivalence need to be specialized.
The two fibres may be given their cubic embeddings separately.

\begin{corollary}\label{cor:specialization}
Let $\mathcal X$ be smooth and proper over a discrete valuation
ring $A$. Suppose its generic and special fibres are cubic
hypersurfaces of dimension at least two. If the generic fibre
is retract rational, so is the special fibre.
The same assertion holds for the geometric fibres.
\end{corollary}

\begin{proof}
Let $F$ and $k$ be the fraction and residue fields of $A$,
and denote the generic points of the fibres by $\eta_F$ and
$\eta_k$. By Theorem~\ref{thm:criterion} there is a point
$o\in X_F(F)$ such that $\eta_F\sim_R o$ over $F(X_F)$.

As in \cite[Lemma~8.2]{HS}, specialize at the discrete valuation
ring $\OO_{\mathcal X,\eta_k}$. Its fraction and residue fields
are $F(X_F)$ and $k(X_k)$. The point $\eta_F$ reduces to $\eta_k$.
The point $o$ extends over $A$ by properness, so its reduction
is a $k$-point $\bar o$ of $X_k$. Specialization preserves
$R$-equivalence \cite[p.~689, before Theorem~2]{KollarSpec}, and we obtain
$\eta_k\sim_R\bar o$ over $k(X_k)$. The criterion now applies
to the special fibre.

A retraction of the geometric generic fibre is defined over
some finite extension of $F$. Extend the valuation to this field, with
discrete value group and finite residue extension. We can then
apply the result just proved and pass to $\bar k$.
\end{proof}

Theorem~\ref{thm:criterion} also allows us to apply a result of
Hotchkiss and Stapleton on variation of $R$-equivalence.

\begin{corollary}\label{cor:moduli}
The retract rational locus in the moduli space of smooth complex
cubic threefolds is a countable union of proper closed subsets.
\end{corollary}
\begin{proof}
Let $U$ be the open set of smooth cubic forms in $\PP^{34}$ and
$q\colon U\to\mathcal M$ the geometric quotient by $\operatorname{PGL}_5$.
Apply \cite[Lemma~8.1 and Theorem~8.3]{HS} to the universal cubic
over $U$ and the identity morphism $U\to U$, whose fibres are
points. By Theorem~\ref{thm:criterion} the retract rational locus
in $U$ is a countable union $\bigcup_i B_i$ of closed subsets.

Replace each $B_i$ by the invariant closed subset
$\bigcap_{g\in\operatorname{PGL}_5(\C)}g B_i$. This preserves
the union. Indeed, the orbit of any point in the locus is
contained in some $B_i$, since an irreducible complex variety
cannot be covered by countably many proper closed subsets.
The new sets have closed images under $q$, and each image is
proper by \cite[Corollary~1.4]{EGS}.
\end{proof}

Passing from points to zero-cycles gives a decomposition of the diagonal.

\begin{corollary}\label{cor:diagonal}
Under the equivalent conditions of Theorem~\ref{thm:criterion}, the degree map $\operatorname{CH}_0(X_L)\to\Z$ is an isomorphism for every extension $L/k$, and $X$ admits an integral Chow decomposition of the diagonal.
\end{corollary}
\begin{proof}
Fix $o\in X(k)$. Each closed point $z$ of $X_L$ gives an
$L(z)$-point which is $R$-equivalent, and hence rationally
equivalent, to $o_{L(z)}$. Pushing this equality of zero-cycle
classes down to $L$ gives $[z]=[L(z):L]\,[o_L]$. Thus
$1\mapsto[o_L]$ is inverse to the degree map.

In particular, over $K$ we have $[\eta]=[o_K]$ in
$\operatorname{CH}_0(X_K)$. These classes are the restrictions
of $[\Delta_X]$ and $[X\times\{o\}]$ over the generic point
of the first factor of $X\times X$. By the localization
sequence their difference is represented by a cycle supported
on $D\times X$ for some proper closed subset $D\subset X$.
\end{proof}

Conversely, an integral decomposition of the diagonal implies
universal $\CH_0$-triviality. Indeed, after any field extension,
a correspondence supported on $D\times X$ acts trivially on
zero-cycles by the moving lemma. The action of the diagonal
therefore factors through the degree map.

\Needspace{7\baselineskip}

\section{Cubics with a ternary summand}\label{sec:ternary}

Consider a smooth cubic of the form $f(u)+G(v)=0$. Two kinds of
lines enter our argument. The line joining $[u:0]$ to $[0:v]$,
for a general point $[u:v]$ of $X$, cuts out an orbit of order
three. The lines joining a zero of $f$ to a zero of $G$ lie
entirely on $X$. We shall use these to construct chains of
rational curves.

\subsection{Descent after adjoining the cube roots of unity}

\begin{proposition}\label{prop:cyclotomic}
Let $X$ be a smooth cubic of dimension at least two over a field $k$ of
characteristic different from three. Suppose its equation is
$f(u)+G(v)=0$ with both blocks nonempty. Then $X$ is retract rational
over $k$ if and only if it is retract rational over $L=k(\zeta)$,
where $\zeta$ is a primitive cube root of unity.
If $X_L$ admits an ambient retraction of degree $d$, then $X$ admits
one over $k$ of degree at most $4d$.
\end{proposition}
\begin{proof}
Let $\sigma[u:v]=[\zeta u:v]$. For a general $p=[u:v]\in X$
the equation of $X$ on the line $[su:tv]$ reduces to
$f(u)(s^3-t^3)=0$, with $f(u)\ne0$. Thus the three intersections
are $p,\sigma p,\sigma^2p$, and in particular
\begin{equation}\label{eq:blockchord}
                      (\sigma p)*(\sigma^2p)=p .
\end{equation}

Ascent is immediate by base change. For descent assume $[L:k]=2$
and choose an ambient retraction $r$ over $L$ by
Theorem~\ref{thm:criterion}. To get two distinct secant arguments on $X$, precompose $r$
and $\bar r$ with $\sigma$ and $\bar\sigma=\sigma^2$, respectively.
Then
\[
                 r_0(z)=r(\sigma z)*\bar r(\sigma^2 z)
\]
descends to $k$ by symmetry. At a general point $p$ of $X$ its
value is $(\sigma p)*(\sigma^2p)=p$ by the chord identity
\eqref{eq:blockchord}.

For degree-$d$ forms representing $r$ and their conjugates
representing $\bar r$, the secant formula \eqref{eq:secant}
gives degree-$4d$ forms. Conjugation negates this vector, so
dividing it by $\zeta-\zeta^2$ gives forms over $k$.
\end{proof}

\Needspace{8\baselineskip}
\subsection{Chords and a line on the cubic}\label{subsec:conics}

The next observation tells us what remains to be proved about
the orbit. If two of its points (one of them generic) are
$R$-equivalent, their third point can be joined to a constant
point on any $k$-line of $X$.

\begin{lemma}\label{lem:conic}
Let $\ell_0$ be a $k$-line on a smooth cubic hypersurface $X$ of
dimension $n\geq 2$. In the plane spanned by $\ell_0$ and the
generic point of $X$ the residual conic is smooth.
\end{lemma}
\begin{proof}
The residual conic in the generic plane through $\ell_0$ is
the generic fibre of $\operatorname{Bl}_{\ell_0}X\to\PP^{n-1}$.
It is regular since the blowup is smooth. It remains to check
geometric regularity.

Fix $a\in\ell_0(k)$. Over $k(X)$ the plane is
$\langle\ell_0,\eta\rangle$, and the line $a\eta$ meets the
conic in the two distinct points $\eta$ and $a*\eta$ by
Lemma~\ref{lem:secant}. This rules out a double line. If the
conic were a pair of distinct geometric lines, their intersection
would be the unique projective solution of the linear equations
given by the partial derivatives. It would therefore be a rational
singular point over the field of the generic plane, even in
characteristic two, contradicting regularity.
\end{proof}

\Needspace{8\baselineskip}
\begin{lemma}\label{lem:chord}
Let $X$ be a smooth cubic of dimension at least two, let $K=k(X)$ and let
$\ell_0\subset X$ be a $k$-line. Suppose $q\in X(K)$ satisfies
$q\sim_R\eta$ and $\eta*q$ is defined. Then $\eta*q$ is
$R$-equivalent to any point of $\ell_0(k)$.
\end{lemma}
\begin{proof}
Fix $o\in\ell_0(k)$. The points $\eta$ and $\eta*o$ lie on the
residual conic in $\langle\ell_0,\eta\rangle$. By
Lemma~\ref{lem:conic} the conic is smooth, and since it contains
$\eta$ it is isomorphic to $\PP^1_K$. Thus
\[
                         q\sim_R\eta\sim_R\eta*o .
\]
Since $K$ is infinite, Lemma~\ref{lem:join} gives a single link
from $q$ to $\eta*o$. The involution $\tau_\eta$ is defined at
both endpoints. Composing with it and extending by properness
gives a link from $\eta*q$ to $\eta*(\eta*o)=o$.
\end{proof}

\Needspace{7\baselineskip}
\subsection{Reflections of the plane cubic}

\begin{mainproof}{Theorem}{thm:ternary}
By Proposition~\ref{prop:cyclotomic} we may work over $L$.
Write $p=\eta$ and let $\sigma[u:v]=[\zeta u:v]$. A nontrivial
zero of $G$ gives a point $b$ in the second block. The lines
joining $b$ to points of the plane cubic $f=0$ lie on $X$.
We shall use them first to prove $p\sim_R\sigma p$ and then
apply Lemma~\ref{lem:chord} to reach $b$.

After a change of coordinates and division by a scalar we may write
\[
                 f=u_0^3+u_1^3+u_2^3-3\lambda u_0u_1u_2 .
\]
\Needspace{8\baselineskip}
In these coordinates we can factor $\sigma$ into reflections with
centres on $f=0$. For $0\le i<j\le2$ and $a^3=1$ put
\begin{equation}\label{eq:reflection}
 A_{ij}(a)=[e_i-ae_j],\qquad
 r_{ij}(a)\colon (u_i,u_j)\longmapsto(a^{-1}u_j,au_i),
\end{equation}
leaving the remaining coordinates fixed. Each such reflection
preserves $f$ and is the secant involution of $X$ with centre
$A=A_{ij}(a)$. Indeed, the vector $e_i-ae_j$ represents a point of
$f=0$, and the difference between a vector and its image is a
multiple of this vector. We denote the reflection by $r_A$.

Every product of two such reflections preserves the $R$-class
of $p$. Indeed, for centres $A,B$ the two lines $Ab$ and $bB$
join $A$ to $B$ on $X$. Taking the third point from $p$ along
this chain joins $r_A(p)$ to $r_B(p)$, since $\tau_p$ is defined
at $A,b,B$. Applying $r_B$ gives $r_Br_A(p)\sim_R p$.

Now $r_{ij}(1)r_{ij}(a)$ scales the coordinates $i,j$ by $a,a^{-1}$.
Hence
\[
       \sigma=r_{01}(1)r_{01}(\zeta)\,r_{12}(1)r_{12}(\zeta^2)
\]
preserves the $R$-class of $p$. Thus $p\sim_R\sigma p$.
Lemma~\ref{lem:chord} applied to the line $Ab$ now yields
$\sigma^2p=p*(\sigma p)\sim_R b$ by the chord identity
\eqref{eq:blockchord}. Applying $\sigma$, which fixes $b$, gives
$p\sim_R b$. Theorem~\ref{thm:criterion} proves retract rationality.

Over $\C$ smoothness of $X$ forces both summands to be smooth.
The plane cubic has a Hesse form \cite[Lemma~1]{AD}, and $G$ has
a nontrivial zero since $m\ge2$. For the Fermat hypersurface take
$\lambda=0$ and $b=[1:-1:0:\cdots:0]$ in the second block.
\end{mainproof}

For a complex threefold, change the binary summand to $v_1^3+v_2^3$.
In the Hesse coordinates for $f$, the weights $(0,1,2,1,2)$
then give a form-preserving symmetry of order three with
eigenvalue multiplicities $(1,2,2)$. This puts the threefold
in the family of Theorem~\ref{thm:symmetry}, which we study next.

\Needspace{7\baselineskip}
\section{Cubics with a symmetry of order three}\label{sec:symmetry}

The three eigenspaces play different roles in the construction.
In one we choose a zero of a cubic form. In a second, of dimension
two, we use the roots of a binary cubic. The coordinates in the third
serve as parameters. This description also works over a field without
a primitive cube root of unity.

\subsection{The equation and the orbit of the generic point}

\begin{theorem}\label{thm:blocks}
Let $k$ have characteristic different from three, $a\geq2$ and
$m\geq1$. Let $X\subset\PP^{a+m+1}_k$ be a smooth cubic with equation
\begin{equation}\label{eq:blocks}
             A(x)+B(y)+G_3(z)+M(x,y,z)=0 ,
\end{equation}
where $x,y,z$ are blocks of $a,2,m$ variables, respectively, and $M$
is trilinear. Suppose $A$ has a nontrivial zero over $k$ and $B$
splits into linear factors over $k$. Then $X$ is retract rational
over $k$ and $X/\mu_3$ is $k$-rational for the action
\[
                   \xi\cdot(x,y,z)=(\xi x,\xi^{-1}y,z).
\]
\end{theorem}

On each coordinate subspace the partial derivatives in the other
blocks vanish. By Euler's identity and smoothness, the gradient of
each pure cubic form therefore vanishes only at the origin over
$\bar k$. In particular $B$ has three distinct roots. Taking two of
them as coordinate points, we can write
\begin{equation}\label{eq:binary}
                 B(y)=b y_1^2y_2+d y_1y_2^2,\qquad bd\ne0 .
\end{equation}
Choose $v\in k^a\setminus\{0\}$ with $A(v)=0$. The line $\ell_0$
joining $[v:0:0]$ to $o=[0:e_2:0]$, where $e_2=(0,1)$, lies on $X$.

Let $\zeta$ be a primitive cube root of unity in $\bar k$ and put
$\sigma(x,y,z)=(\zeta x,\zeta^2y,z)$. As in \S\ref{sec:ternary},
we take the third point of the chord of two members of the orbit.
Write
\[
                        d_0=(\sigma\eta)*(\sigma^2\eta) .
\]
Here the three orbit points span a plane, and $d_0$ is distinct
from $\eta$. We shall see that the line $\eta d_0$ is tangent
to $X$ at $\eta$. The proof then has two steps. By varying this
tangent we join $d_0$ to a constant point. To relate $\eta$ and
$d_0$ we vary the pair $\{\sigma\eta,\sigma^2\eta\}$ on an auxiliary
curve. Since the constructions depend only on the unordered pair,
we can work throughout over $K=k(X)$.

\Needspace{6\baselineskip}
\subsection{The tangent through the third point}\label{sec:orbitplane}

On a tangent line $[sp+tw]$ at $[p]\in X$, the cubic restricts
to $t^2(F(w)t+P_F(w,p)s)$. When the line meets $X$ properly,
its residual point is therefore represented by
\begin{equation}\label{eq:residual}
                  \Theta_F(p,w)=F(w)p-P_F(w,p)w .
\end{equation}

\begin{lemma}\label{lem:orbitplane}
The orbit of $\eta$ spans a plane cutting $X$ in a smooth cubic
curve. The chord through $\sigma\eta$ and $\sigma^2\eta$ has third
point $d_0\in X(K)$, and the line $\eta d_0$ cuts out $2\eta+d_0$.
\end{lemma}
\begin{proof}
Write $\eta=[x:y:z]$. Since the weights are distinct, the orbit
spans the plane $[sx:ty:wz]$. Its section with $X$ is
\begin{equation}\label{eq:orbitplane}
         A(x)s^3+B(y)t^3+G_3(z)w^3+M(x,y,z)stw=0 .
\end{equation}
The three block directions $[x],[y],[z]$ are jointly generic in
$\PP^{a-1}\times\PP^1\times\PP^{m-1}$. Indeed, for general
directions all three pure coefficients are nonzero, so the
plane cubic \eqref{eq:orbitplane} meets $stw\ne0$ over the
algebraic closure. This proves dominance of the map taking a
point to its block directions.

A singular point would have $stw\ne0$. Multiplying the three
partial derivative equations would then give
$M(x,y,z)^3=-27A(x)B(y)G_3(z)$. By genericity this would be a
polynomial identity, impossible since every linear factor of $B$
occurs on the right with multiplicity one.

On this smooth cubic $\sigma$ has no fixed point, since the
three coordinate vertices miss the curve. Over $\bar K$ choose
an origin. The morphism $q\mapsto\sigma q-q$ misses the origin
and is therefore constant. Thus $\sigma$ and $\sigma^2=\sigma^{-1}$ are translations by
opposite points. In particular
$[\sigma\eta]+[\sigma^2\eta]\sim 2[\eta]$ as divisors. The chord through $\sigma\eta,\sigma^2\eta$ and
the tangent at $\eta$ consequently have the same residual point,
since linearly equivalent points on a genus-one curve coincide.
This point $d_0$ is defined over $K$ by the tangent construction,
and $d_0\ne\eta$ since the orbit spans the plane.
\end{proof}

\subsubsection{Moving the tangent.}
As the tangent at $\eta$ varies in the tangent hyperplane, its
third point describes a rational family. To join $d_0$ to any
given $k$-line $\ell_0\subset X$, we need one tangent whose third
point lies on $\ell_0$. This is provided by the residual conic of
Lemma~\ref{lem:conic}.

\Needspace{13\baselineskip}
\begin{lemma}\label{lem:tangentlink}
Let $X$ be a smooth cubic hypersurface of dimension at least two
over $k$, let $K=k(X)$ and let $\ell_0\subset X$ be a $k$-line.
Suppose a line over $K$ cuts out $2\eta+d_0$ on $X_K$, with
$d_0\ne\eta$. Then $d_0$ can be joined over $K$ to any
$o'\in\ell_0(k)$ by two links of degrees at most three and one,
respectively.
\end{lemma}
\begin{proof}
In $\langle\ell_0,\eta\rangle$ the residual conic is smooth
by Lemma~\ref{lem:conic}. Its tangent at $\eta$ meets $\ell_0$
at a point $d_1\in\ell_0(K)$ and cuts out $2\eta+d_1$ on $X_K$.

If $d_0\ne d_1$, vary the tangent in the pencil spanned by
$\eta d_0$ and $\eta d_1$. As $w$ runs along $d_0d_1$ in
$T_\eta X$, the cubic vector $\Theta_F(\eta,w)$ of
\eqref{eq:residual} gives the residual point and represents $d_i$
at $w=d_i$. By properness this gives a link of degree at most
three. The second link runs along $\ell_0$ from $d_1$ to $o'$.
We take a constant link whenever the endpoints coincide.
\end{proof}

Applying the lemma to the line $\ell_0$ chosen after
\eqref{eq:binary} gives two links from $d_0$ to $o$.

\Needspace{7\baselineskip}
\subsection{Varying an unordered pair}\label{sec:pairofpoints}

We have joined $d_0$ to $o$. How can we move the pair
$\{\sigma\eta,\sigma^2\eta\}$ so that the third point of its
chord also moves? On the orbit cubic the complete linear
system of this pair is cut out residually by lines through
$d_0$. Every chord in that pencil has the same third point $d_0$.

Instead we put three collinear points on a second plane cubic
$C$ and map them to the three orbit points in $X$. A line through
the point above $\eta$ supplies a pair on $C$, and we take the
third point of the chord of its images in $X$.

\Needspace{12\baselineskip}
\begin{lemma}\label{lem:triplecover}
Let $C$ be a smooth plane cubic over an intermediate field
$k\subseteq k_1\subseteq K$, with $K=k_1(C)$. Suppose
$j\colon C\to X_{k_1}$ takes the generic point $p$ to $\eta$
and a point $O\in C(k_1)$ to $o\in X(k)$. Suppose a line through
$p$ cuts out $p+D$, where $D$ has two geometric points whose
images under $j$ are distinct and span a proper secant of $X_K$.
If the third point $d_0$ of that secant can be joined by a chain
over $K$ to $o'\in X(k)$, then $\eta$ can be joined to $o'$
with one additional link.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:secant}, projection from $p$ gives a separable
double cover $\pi\colon C_K\to\PP^1_K$ with involution $\iota_p$.
The secant $j*(j\circ\iota_p)$ is defined at the two points of
$D$ and is invariant under $\iota_p$. It therefore descends to
a map $g$ on the pencil through $p$, extended by properness.
The line cutting out $p+D$ maps to $d_0$.

For the other endpoint take the line $pO$. Its third point on
$C$ is $p'=\iota_O(p)$, where $\iota_O$ is the secant involution
with centre $O$. Since $\iota_O$ is birational over $k_1$,
$j(p')$ is obtained from $\eta$ by a $k$-automorphism of $K$.
Since $j(p')$ is generic, its chord with $o$ is transverse.
Thus the second endpoint is
\[
           g(pO)=o*j(p')=(\iota_O^*\circ\tau_o^*)(\eta),
\]
where both pullbacks act on $K=k_1(C)=k(X)$.
Append the chain from $d_0$ to $o'$, using a constant first
link if the two lines coincide. Applying the inverse field
automorphism to this chain takes its first endpoint to $\eta$,
fixes $o'$ and preserves all degrees.
\end{proof}

\Needspace{10\baselineskip}
\subsection{An elliptic curve through the orbit}\label{sec:secondcubic}

The two requirements of Lemma~\ref{lem:triplecover} suggest an
equation $c_0R^3+Q(T)=0$ with $Q$ quadratic. The vertical lines
cut out the orbits under $R\mapsto\zeta^{-1}R$, and the projective
closure has a single point at infinity. We obtain the quadratic
by varying $x$ in the direction of the zero $v$ of $A$. The two
binary coordinates allow us to make the coefficient of $R^3$
independent of $T$.

\begin{proof}[Proof of Theorem~\ref{thm:blocks}]
Work on the chart $z_m=1$ over $k_0=k(z_1,\ldots,z_{m-1})$.
Put $h=G_3(z)$ and $L_i(w)=M(w,e_i,z)$ for $i=1,2$.
Choose a complement $U$ to $kv$ in $k^a$ and take a generic
direction $[u]\in\PP(U)$, normalizing its first coordinate to one
in a chosen basis. Adjoin two further independent parameters
$\lambda,\mu$ and put $k_1=k_0(u,\lambda,\mu)$.

\subsubsection{Choosing the coordinates.}
Give $R$ weight $-1$ and $T$ weight zero. For an affine linear
polynomial $S(T)$ put
\begin{equation}\label{eq:orbitcoordinates}
           x=\frac{u+Tv}{R},\qquad
           y_1=\frac{\mu S(T)}{R^2},\qquad y_2=\frac{R}{\mu} .
\end{equation}
After multiplying \eqref{eq:blocks} by $R^3$, the coefficient of
$R^3$ is $h+\bigl(dS(T)+L_2(u+Tv)\bigr)/\mu$. To make it constant
take
\[
                S(T)=\frac{\lambda-L_2(u+Tv)}{d}.
\]
The equation becomes
\begin{equation}\label{eq:ellipticorbit}
                   c_0R^3+Q(T)=0 ,
\end{equation}
where
\[
       c_0=h+\lambda/\mu,\qquad
       Q(T)=A(u+Tv)+\mu S(T)\bigl(L_1(u+Tv)+bS(T)\bigr).
\]
Here $c_0\ne0$, and $\deg Q\leq2$ since $A(v)=0$.

\Needspace{8\baselineskip}
\subsubsection{Smoothness.}
To see that $Q$ is a separable quadratic, specialize
the polynomial $Q$ at $\mu=0$. The resulting equation
$A(u+Tv)=0$ cuts out the residual intersection on the generic
line through $[v]$, with $[v]$ at infinity. For $a\geq3$
the two residual points are distinct by Lemma~\ref{lem:secant}.
For $a=2$ they are the other two roots of the smooth binary
cubic. Thus the coefficient of $T^2$ and the discriminant are
nonzero at $\mu=0$ and hence also for generic $\mu$, even in
characteristic two.

An affine singularity of \eqref{eq:ellipticorbit} would require
$R=0$ and a multiple root of $Q$. At the unique point at infinity
$O=[1:0:0]$ in coordinates $[T:R:W]$, the $W$-derivative is the
leading coefficient of $Q$. Thus the projective cubic $C$ is smooth.

\Needspace{8\baselineskip}
\subsubsection{The map to $X$.}
At the generic point $p=(t,r)$ of $C$, the coordinates
\eqref{eq:orbitcoordinates} give a point of $X$. Projection of
$x$ onto $U$ gives $u/r$, whose first coordinate recovers $1/r$.
The coefficient of $v$ gives $t/r$. We then recover
$\mu=r/y_2$ and $\lambda=d y_1r^2/\mu+L_2(u+tv)$.
Hence the residue field of the image point, generated by its
affine coordinates over $k$, is $k_1(C)$. Since
\[
   \operatorname{trdeg}_k k_1(C)=(m-1)+(a-2)+2+1=a+m=\dim X ,
\]
this point is generic on $X$. We identify $K=k_1(C)$,
and properness extends the formulas to a morphism
$j\colon C\to X_{k_1}$ with $j(p)=\eta$.

Clearing denominators in \eqref{eq:orbitcoordinates} gives
\begin{equation}\label{eq:orbitmap}
       j(T,R)=[R(u+Tv):\mu S(T):R^3/\mu:R^2z] .
\end{equation}
The line at infinity cuts out $3O$, while $R=0$ meets $C$ simply
at $O$. Thus $T,R$ have poles of orders three and two at $O$
and are regular elsewhere. The four groups of coordinates in
\eqref{eq:orbitmap} have pole orders at most $5,3,6,4$, respectively.
Only $R^3/\mu$ has a pole of order six, so $j(O)=o$.

\subsubsection{The two lines.}
The vertical line $T=t$ cuts out $p+D$, where $D=p_1+p_2$ and
\[
                 p_1=(t,\zeta^2r),\qquad p_2=(t,\zeta r).
\]
Their images are $\sigma\eta,\sigma^2\eta$, respectively, and the
pair is defined over $K$. The horizontal line $R=r$ cuts out
$p+O+p'$ with $p'=\iota_O(p)$.

\begin{center}
\begin{minipage}{\linewidth}
\centering
\refstepcounter{figure}\label{fig:orbit}
\setlength{\unitlength}{1pt}
\begin{picture}(404,113)
\small
\put(91,105){\makebox(0,0){On the auxiliary cubic $C$}}
\put(313,105){\makebox(0,0){In the orbit plane}}
\put(51,8){\line(0,1){84}}
\put(8,26){\line(1,0){167}}
\put(51,26){\circle*{3}}
\put(51,54){\circle*{3}}
\put(51,81){\circle*{3}}
\put(106,26){\circle*{3}}
\put(163,26){\circle*{3}}
\put(40,17){\makebox(0,0){$p$}}
\put(64,82){\makebox(0,0){$p_1$}}
\put(64,55){\makebox(0,0){$p_2$}}
\put(106,38){\makebox(0,0){$p'$}}
\put(163,38){\makebox(0,0){$O$}}
\put(24,69){\makebox(0,0){$T=t$}}
\put(134,13){\makebox(0,0){$R=r$}}
\put(222,71){\line(1,0){173}}
\put(290,9){\line(1,1){81}}
\put(241,71){\circle*{3}}
\put(293,71){\circle*{3}}
\put(352,71){\circle*{3}}
\put(307,26){\circle*{3}}
\put(241,83){\makebox(0,0){$\sigma\eta$}}
\put(293,83){\makebox(0,0){$\sigma^2\eta$}}
\put(363,60){\makebox(0,0){$d_0$}}
\put(296,29){\makebox(0,0){$\eta$}}
\put(357,30){\makebox(0,0){tangent at $\eta$}}
\end{picture}\par
\smallskip
{\small\textsc{Figure~\thefigure.} The map $j$ takes the collinear points
$p,p_1,p_2$ to the vertices of the orbit triangle.\par}
\end{minipage}
\end{center}

The two lines through $p$ in Figure~\ref{fig:orbit} give the endpoints
of our first link. The map $g$ of Lemma~\ref{lem:triplecover} takes
the horizontal line to $o*j(p')$ and the vertical line to $d_0$. Appending
the two links of Lemma~\ref{lem:tangentlink} gives
\[
          o*j(p')\ \xrightarrow{\ g\ }\ d_0\
                   \longrightarrow\ d_1\ \longrightarrow\ o .
\]
By Lemma~\ref{lem:triplecover} a change of coefficients takes
the first endpoint to $\eta$ and fixes $o$. Theorem~\ref{thm:criterion}
now gives retract rationality.

\subsubsection{The quotient.}
The action of $\mu_3$ fixes $k_1$ and $t$ and sends $r$ to
$\xi^{-1}r$. Since $T$ has pole divisor $3O$, we have
$[K:k_1(t)]=3$. The basis $1,r,r^2$ has distinct weights, so
\[
                 K^{\mu_3}=k_1(t)=k_0(u,\lambda,\mu,t)
\]
is purely transcendental over $k$, even when $\zeta\notin k$.
\end{proof}

\Needspace{8\baselineskip}
\subsection{The complex case and the Klein cubic}\label{sec:kleinfamily}

\begin{mainproof}{Theorem}{thm:symmetry}
The operations $\sigma\mapsto\zeta\sigma$ and
$\sigma\mapsto\sigma^{-1}$ generate all permutations of the three
weights and preserve the projective group. We may therefore arrange the multiplicities
of $1,-1,0$ modulo three in the order $a,2,m$, with $a\geq2$
and $m\geq1$, since $n+2\geq5$. An invariant cubic monomial either
lies in one block or uses each block once. This gives precisely
\eqref{eq:blocks}. Over $\C$ the binary form splits and $A$ has
a nontrivial zero. Theorem~\ref{thm:blocks} gives retract rationality
of $X$ and rationality of the quotient. Twisting by the cyclic group
only rescales $A$ and $B$ (Proposition~\ref{prop:equivariance}).
All twists are therefore retract rational, and
Theorem~\ref{thm:equivariant} gives the equivariant retraction.

For a threefold the weights can be written $1,1,2,2,0$. The
invariant forms are
\[
             A(x_1,x_2)+B(y_1,y_2)+hz^3+zH(x,y)
\]
with $H$ bilinear.

For the dimension count, keep track of the symmetry as well as
the cubic. The invariant forms have $4+4+1+4=13$ coefficients,
and the smooth ones form a nonempty open set by the Fermat example.
The group of changes of basis commuting with the symmetry is
$\GL(2)^2\times\GL(1)$, of dimension nine, and its scalar matrices
account for rescaling the equation. Since a smooth cubic threefold
has finite automorphism group, the pairs have $13-9=4$ moduli
and forgetting the symmetry has finite fibres \cite[Lemma~17]{Hartlieb}.

For the Klein cubic, Adler's representation \cite{Adler} of
$\operatorname{PSL}_2(\mathbf F_{11})$ preserves the form and has
trace $-1$ on every element of order three
\cite[\S6, Table~1]{Hartlieb}. Since this trace is real, the two
nonreal eigenvalues have the same multiplicity $e$. The trace is
then $5-3e=-1$, so $e=2$ as required.
\end{mainproof}

\begin{remark}
The weights above agree, up to a common shift, with type $T_3^4$
in Gonz\'alez-Aguilera and Liendo \cite[Theorem~3.5, p.~33]{GL}.
That entry lists dimension two and writes the mixed term as
$zL(x)M(y)$. Invariance allows all four coefficients of $H$.
For instance, adding $\lambda z(x_1y_1+x_2y_2)$ to the Fermat
equation gives a smooth cubic for general $\lambda$, with $H$ of
rank two. Changes of basis in the two weight spaces preserve
this rank. For the full space $E_\sigma$ of invariant forms,
the dimension formula of \cite[(3.1) and Lemma~3.4]{GL} gives
$D=\dim E_\sigma-\sum_j n_j^2=13-(2^2+2^2+1^2)=4$, where
$n_j$ is the multiplicity of weight $j$.
\end{remark}

\begin{corollary}\label{cor:minimal}
Let $X$ be a complex cubic threefold as in Theorem~\ref{thm:symmetry}.
For the principal polarization $\theta$ on $J(X)$, the class
$\theta^4/4!$ is algebraic. The integral Hodge conjecture for
one-cycles holds on $J(X)$.
\end{corollary}
\begin{proof}
By Corollary~\ref{cor:diagonal}, $X$ is universally $\CH_0$-trivial.
Voisin's criterion \cite[Theorem~1.7]{Voisin} gives the first assertion.
The second follows from Beckmann and de Gaay Fortman
\cite[Theorem~1.1]{BdGF}.
\end{proof}

For the Klein cubic one can also start with the intermediate
Jacobian. Roulleau \cite[remark after Theorem~2 in the arXiv version]{Rou}
identifies it, as an abelian variety, with a product of five
elliptic curves. The integral Hodge conjecture for one-cycles on
this product \cite[Theorem~1.2]{BdGF} applies to the minimal class
of the given principal polarization, independently of the product
polarization. Voisin's criterion then gives universal
$\CH_0$-triviality directly.

\Needspace{9\baselineskip}
In \S\ref{sec:secondcubic} we used the two coordinates of the binary
block to make the coefficient of $R^3$ independent of $T$. Suppose
instead that each block in \eqref{eq:blocks} has three variables.
When $M=0$, Theorem~\ref{thm:ternary} gives retract rationality.
The general case with $M\ne0$ remains open.

\begin{question}\label{q:ternaryblocks}
Let $X\subset\PP^8_\C$ be a smooth cubic sevenfold whose defining
form is preserved by a linear transformation $\sigma$ of order
three with eigenvalue multiplicities $(3,3,3)$. Is $X$ retract
rational? Can one choose an ambient retraction commuting with
$\sigma$? Is $X/\langle\sigma\rangle$ rational?
\end{question}

\Needspace{8\baselineskip}
\subsection{Degrees of the links}\label{sec:linkdegrees}

The first link $g$ in the chain of \S\ref{sec:secondcubic} comes
from the pencil through $p$. To estimate its degree we count
the common zeros of the secant coordinates where the two points
of a pair come together. We count with multiplicities so that
the argument applies also in characteristic two.

For vectors $x,y$ on $F=0$ put $w=y-x$. The secant formula
\eqref{eq:secant} becomes
\begin{equation}\label{eq:vanishing}
                  S_F(x,y)=-F(w)x-P_F(x,w)w .
\end{equation}
Indeed, $P_F(x,y)=P_F(x,w)$ and
$P_F(y,x)-P_F(x,y)=F(x-y)=-F(w)$. Since $F(x+w)=0$, we have
$P_F(x,w)=-P_F(w,x)-F(w)$. Thus if all entries of $w$ belong
to an ideal $I$, then $P_F(x,w)\in I^2$ and every entry of
$S_F(x,y)$ belongs to $I^3$.

\Needspace{9\baselineskip}
\begin{corollary}\label{cor:boundedlinks}
Under the hypotheses of Theorem~\ref{thm:blocks}, let
$c\in X(k)$ lie on a $k$-line contained in $X$. The generic
point $\eta$ can be joined to $c$ over $K=k(X)$ by three links
of degrees at most $6,3,1$, respectively, or by a single link
of degree at most $52$. For the complex cubics of
Theorem~\ref{thm:symmetry} these bounds hold for every $c\in X(\C)$.
\end{corollary}
\begin{proof}
Use the chosen line in Lemma~\ref{lem:tangentlink} to join $d_0$
to $c$ by links of degrees at most three and one. The first
link, from $o*j(p')$ to $d_0$, is unchanged. We may compute its
degree before applying the field automorphism of
Lemma~\ref{lem:triplecover}. The coordinates \eqref{eq:orbitmap}
are sections of $\OO_C(6O)$, so $\deg j^*\OO_X(1)\leq6$.

The pullback $g\circ\pi$ on $C_K$ is the secant $j*(j\circ\iota_p)$.
By the secant formula \eqref{eq:secant}, its coordinates are
sections of a line bundle of degree at most $4\cdot6$.
They do not vanish simultaneously at either point of $D$.

\Needspace{12\baselineskip}
Take the flex $O$ as origin. Three collinear points sum to zero,
so $\iota_p(x)=-p-x$. Its fixed point scheme is therefore
$Z=[2]^{-1}(-p)$. Since multiplication by two has degree four,
$\deg Z=4$ even when $Z$ is nonreduced.

Near any point of $Z$, represent $j$ and $j\circ\iota_p$ by
vectors $x,y$ normalized in the same affine chart. Since $\iota_p$
restricts to the identity on $Z$ as a scheme, the two maps agree
on $Z$ and every entry of $y-x$ belongs to its ideal. By
\eqref{eq:vanishing} and the calculation following it, the secant
coordinates vanish along $3Z$. Removing this common divisor gives
\[
        2\deg g=\deg(g\circ\pi)\le 4\cdot6-3\deg Z=12 .
\]
Hence $\deg g\le6$. The change of coefficients preserves the
degrees and fixes $c$. Lemma~\ref{lem:join} over the infinite
field $K$ gives a single link of degree at most $4(6+2\cdot3+1)=52$.

For the complex cubics of Theorem~\ref{thm:symmetry} every point
lies on a line in $X$. Indeed, the quadratic and cubic terms at the
point have a common zero in the projective space $\PP^{n-1}$ of
tangent directions, since $n\geq3$.
\end{proof}

Thus there is a rational map
$X\times\PP^1\dashrightarrow X$ whose restrictions at $0$ and $1$
are the identity and the constant map to $c$. The degree bound
$52$ is in the parameter of $\PP^1$. The coefficients lie in
$k(X)$, so this estimate gives no bound for the degree of an
ambient retraction.

\Needspace{11\baselineskip}
\subsection{Comparison with Tschinkel and Zhang}\label{sec:comparison}

\begin{proposition}\label{prop:comparison}
Consider the two stably rational cubic threefolds of Tschinkel and
Zhang \cite[Propositions~5.1 and~5.3]{TZ} given in coordinates
$[x:y:u:v:w]$ by $G_1+w^3=0$ and $G_2+2w^3=0$, respectively, where
\[
\begin{aligned}
 G_1&=(v-2u)x^2+3(v+2u)y^2+3u^2v-v^3,\\
 G_2&=v(x^2+2xy)+u(x^2+xy+y^2)+u^3-uv^2+v^3 .
\end{aligned}
\]
Only the first belongs over $\C$ to the locus of
Theorem~\ref{thm:symmetry}. Neither threefold is isomorphic over
$\C$ to the Fermat or the Klein cubic.
\end{proposition}
\begin{proof}
Write $F_i=G_i+\gamma_i w^3$ with $(\gamma_1,\gamma_2)=(1,2)$.
Scaling $w$ by $\zeta$ gives multiplicities $(4,1)$ in both cases.
To look for another symmetry, we express each $G_i$ as a sum of
five cubes with coefficients. Three equal coefficients allow us
to cycle the corresponding linear forms. We shall recover the
five forms from the polar quadrics to see why such a triple is
also necessary.

\subsubsection{Five cubes.}
Write $G=p^2L+q^2M+aL^3+bL^2M+cLM^2+dM^3$. For $G_1$ take
$(p,q)=(x,\sqrt3\,y)$. For $G_2$ put $x'=\sqrt3\,x/2$,
$y'=y+x/2$ and $(p,q)=(x'+y',x'-y')/\sqrt2$. Expanding gives
\[
\renewcommand{\arraystretch}{1.2}
\begin{array}{c|cc|c}
 &L&M&(a,b,c,d)\\ \hline
 G_1&v-2u&v+2u&-(1,15,15,1)/32\\
 G_2&u+2v/\sqrt3&u-2v/\sqrt3&
 (2+3\sqrt3,30-9\sqrt3,30+9\sqrt3,2-3\sqrt3)/64 .
\end{array}
\]
Put $U=bL$ and $V=cM$ to absorb the two mixed terms in $L,M$
into a single cube. With $A=3ac/b^2-1$ and $B=3bd/c^2-1$ we get
\[
      3bcG=AU^3+BV^3+(U+V)^3+3cp^2U+3bq^2V .
\]
Here $A=B=-4/5$ for $G_1$, while $A>0$ and $B<-1$ for $G_2$.
The substitution
\[
  2\xi_{1,2}=U\pm\sqrt{c/A}\,p,\qquad
  2\xi_{3,4}=V\pm\sqrt{b/B}\,q,\qquad \xi_5=-U-V
\]
identifies the four-dimensional space with the hyperplane
$\Pi=\{\sum\xi_i=0\}$ and gives
\[
              3bcG=4A(\xi_1^3+\xi_2^3)+4B(\xi_3^3+\xi_4^3)-\xi_5^3 .
\]
For $G_1$ we can cycle $\xi_1,\xi_2,\xi_3$ and multiply $w$ by
$\zeta$. On $\Pi$ the cycle has eigenvalues $1,1,\zeta,\zeta^2$,
so this gives the required symmetry of $F_1$.

\subsubsection{Recovering the five planes.}
The polar $D_tG(\xi)=dG_\xi(t)$ for $0\ne t\in\Pi$ is diagonal
with entries $c_it_i$ before restriction to $\Pi$, with $c_i\ne0$.
If some $t_i=0$, its rank on $\Pi$ equals the size of the support
of $t$, since $\Pi$ projects onto those coordinates. Otherwise
its rank is at least $5-2=3$. Thus the rank-two directions are
exactly the ten points $[e_i-e_j]$ for $i<j$.

The $w^2$ term contributes independently, so the $w$-axis is
the unique rank-one polar direction for $F_i$. Every symmetry
therefore preserves the kernel $\Pi$ of this polar and permutes
the ten points. The five coordinate planes are precisely the
planes containing six of them. Indeed, $\sum a_i\xi_i=0$ contains
$[e_i-e_j]$ exactly when $a_i=a_j$, and six such pairs require
four equal coefficients.

Since $\sum\xi_i=0$ is the only relation, the $\xi_i$ are permuted
up to a common scalar. For a symmetry of order three this scalar
is a cube root of unity. The cubes $\xi_i^3$ are independent on
$\Pi$ by elimination of $\xi_5$ and comparison of mixed terms.
Thus a three-cycle requires three equal coefficients. For $G_2$
the coefficients $4A,4B,-1$ have multiplicities $2,2,1$, so every
order-three symmetry of $F_2$ acts by a scalar on $\Pi$.

\subsubsection{Distinguishing Fermat and Klein.}
An isomorphism preserves the ample generator of the Picard
group, hence the embedding and the number of rank-one polar
directions. Both examples have one, Fermat has five and Klein
has none. Indeed, if
a nonzero polar $\sum_i(t_{i+1}x_i^2+2t_ix_ix_{i+1})$ of the
Klein cubic were a square, any $t_i\ne0$ would force
$t_{i+1}\ne0$. All five variables would then occur in the linear
form, and its square would contain products of nonadjacent variables.
\end{proof}

\Needspace{10\baselineskip}
\section{Equivariant retractions}\label{sec:eqretraction}

A retraction onto the generic twist gives a family of retractions
parametrized by a second copy of the ambient space. We shall choose
the parameter as a function of the point to be retracted.

\subsection{The generic twist}\label{subsec:generic}

We use left torsors. For a $G$-torsor $T$ over $L/k$ we have
$\twist{T}X=(T\times_k X)/G$, where $G$ acts diagonally.
Since the action on $P=\PP(W)$ comes from a linear action on
$W$, the twist $\twist{T}P$ is the projectivization of an
$L$-vector space. The same construction over a base scheme
gives a projective bundle.

\begin{mainproof}{Theorem}{thm:equivariant}
The domain of a $G$-equivariant retraction is invariant and
contains the generic point of $X$. Twisting gives a retraction
$\twist{T}P\dashrightarrow\twist{T}X$. Restricting to an affine
chart as in the proof of Theorem~\ref{thm:criterion} proves
\textup{(ii)}, and \textup{(iii)} is a special case.

\subsubsection{A family of retractions.}
Assume \textup{(iii)}. Let $Z$ be a second copy of $P$, with
generic torsor $T_Z$ over $L=k(Z)^G$. Write $Y=\twist{T_Z}X$ and
$P'=\twist{T_Z}P$. By hypothesis we have a retraction diagram
$Y\dashrightarrow\mathbf A^m_L\dashrightarrow Y$.
Lift the coordinates of the first map from the residue field
$L(Y)$ to the local ring $\OO_{P',\eta_Y}$. The return map is
defined at the image of $\eta_Y$, so the composite is an ambient
retraction $P'\dashrightarrow Y$ \cite[Lemma~2.1]{SchNorm}.

Pull back the retraction along the torsor $T_Z=\operatorname{Spec}k(Z)$.
Over $k(Z)$ both twists become trivial, and the descent condition
is equivariance for the diagonal action. Thus, viewing the
coefficients as functions of $z\in Z$, we obtain
\[
             R\colon P\times Z\dashrightarrow X,\qquad
             R(gp,gz)=gR(p,z).
\]
Since the retraction fixes $\eta_Y$, the domain of $R$ meets
$X\times Z$ in a dense invariant open $D$ on which $R(x,z)=x$.

\subsubsection{Choosing the parameter.}
We need an equivariant choice $z=s(p)$ whose graph meets $D$
over the generic point $\eta$ of $X$. The diagonal may miss $D$.

Let $U\subset P$ be the free locus and $B=U/G$. Equivariant maps
$U\to Z$ correspond to sections of the projective bundle
\[
             (U\times Z)/G=\PP_B\big((U\times W)/G\big).
\]
At the image $b$ of $\eta$ in $B$ the condition $(p,z)\in D$
descends to a nonempty open of the fibre. This open has a
$k(b)$-point, since the fibre is a projective space and
$k(b)=k(X)^G$ is infinite by $\dim X>0$.

Trivialize the bundle near $b$ and lift the affine coordinates
of that point to $\OO_{B,b}$. The resulting local section gives
an equivariant $s$ defined at $\eta$ with $(\eta,s(\eta))\in D$.
Thus $p\mapsto R(p,s(p))$ is the required retraction.

If $X$ is a smooth cubic hypersurface, its line of defining forms
descends under twisting, even if $G$ acts on it through a nontrivial
character. Every twist is therefore a smooth cubic in a projective
space. In dimension at least two Theorem~\ref{thm:criterion} gives
the last assertion.
\end{mainproof}

\begin{remark}\label{rem:projective-test}
We may equally use in \textup{(iii)} the generic torsor of any
$Z=\PP(V)$ with generically free action induced by a linear
representation. The proof uses $\PP_B((U\times V)/G)$ in place
of $\PP_B((U\times W)/G)$.
\end{remark}

\subsubsection{The equivariant diagonal.}
Let $G$ be a finite group acting generically freely on a smooth
projective complex variety $X$ of dimension $n$. An
\emph{equivariant integral decomposition of the diagonal} is an equality
\[
      [\Delta_X]=[X]\times\alpha+\Gamma
                        \quad\text{in }\CH_G^n(X\times X),
\]
where $\alpha\in\CH_G^n(X)$ has degree one and $\Gamma$ comes
from a cycle supported on $D\times X$ for a proper invariant
closed subset $D\subset X$. By Kresch and Tschinkel
\cite[Theorem~4.4]{KT}, this is equivalent to the existence of
an integral decomposition on every twist. It suffices to test
the generic twist associated with a generically free linear
representation.

In particular, if a smooth cubic of dimension at least two admits
an equivariant ambient retraction as in Theorem~\ref{thm:equivariant},
it admits an equivariant integral decomposition of the diagonal
by Corollary~\ref{cor:diagonal}. Recall also that a $G$-action is
\emph{stably linearizable} if the product with a linear representation
is equivariantly birational to a linear representation. Such an
action admits an equivariant integral decomposition of the diagonal
\cite[Theorem~4.6]{KT}.
\Needspace{7\baselineskip}
\subsubsection{Transfer from a subgroup.}
We will use the following observation for the Fermat and Klein
cubics. Let $H\leq G$ have index $m$ and suppose every $H$-twist
of $X$ is universally $\CH_0$-trivial. Then every $G$-twist $Y$
has a zero-cycle of degree $m$, and $m$ kills its degree-zero
Chow group over every field extension.

Indeed, if $T$ defines $Y$, the finite \'etale scheme $H\backslash T$
has degree $m$. Over it the torsor reduces to $H$ via
$T\to H\backslash T$. Over each field factor the degree map is
therefore an isomorphism. Pushing down a cycle of degree one
from each factor and summing gives the first assertion.
Restriction followed by pushforward multiplies by $m$, giving
the second since the construction commutes with base change.
\Needspace{11\baselineskip}
\subsection{Twists of the two families}

The two families in \S\S\ref{sec:ternary} and~\ref{sec:symmetry}
retain their form after twisting by the block scalings.

\Needspace{10\baselineskip}
\begin{proposition}\label{prop:equivariance}
Let $k$ have characteristic different from three. Each of the
following $\mu_3$-actions admits an equivariant ambient retraction
over $k$. Here $\xi\in\mu_3(R)$ for any $k$-algebra $R$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item On the cubic of Theorem~\ref{thm:ternary},
$\xi\cdot(u,v)=(\xi u,v)$.
\item On the cubic of Theorem~\ref{thm:blocks},
$\xi\cdot(x,y,z)=(\xi x,\xi^{-1}y,z)$.
\end{enumerate}
In particular the complex Klein cubic admits an equivariant
ambient retraction for any given subgroup of order three.
\end{proposition}

\begin{proof}
Both actions are free when every block is nonzero. Let $T$ be
the $\mu_3$-torsor $w^3=\delta$ over $L/k$, with
$\delta\in L^\times$. Dividing the coordinates of weights $0,1,-1$
by $1,w,w^{-1}$ gives invariant coordinates on the twist of the
ambient space. On substituting in the cubic equation, the powers of
$w$ cancel in the trilinear term, and the pure forms change by
\[
       \textup{(i)}\quad f\mapsto\delta f,\qquad
       \textup{(ii)}\quad(A,B)\mapsto(\delta A,\delta^{-1}B).
\]
In case \textup{(i)} the Hesse form is preserved up to scale,
and the second summand retains a nontrivial zero over $L(\zeta)$.
In case \textup{(ii)} the chosen zero of $A$ and all three roots
of $B$ persist, and both $G_3$ and $M$ are unchanged.
Theorem~\ref{thm:ternary} or Theorem~\ref{thm:blocks} gives
retract rationality of the twist. Theorem~\ref{thm:equivariant}
now gives the equivariant retraction.
For the Klein cubic the multiplicities are $(1,2,2)$ for every
subgroup of order three, as shown in \S\ref{sec:kleinfamily}.
Thus case \textup{(ii)} applies.
\end{proof}

\Needspace{10\baselineskip}
\begin{example}
On the Fermat threefold we can also impose equivariance under
the interchange of the last two coordinates. Together with the
action on the first three coordinates this gives the group
$\mu_3\times\mathbf Z/2$. Its action is generically free,
since a general binary vector and its interchange are linearly
independent. Twisting by a torsor under the product amounts to
twisting each block separately. In the first the ternary form
again changes by a scalar. In the second the point $[1:-1]$
is fixed by the interchange and hence descends to a rational
point on the zero locus of the twisted binary form. Theorems~\ref{thm:ternary}
and~\ref{thm:equivariant} therefore apply. This includes
characteristic two, where $\mathbf Z/2$ is the constant group
scheme.
\end{example}

\Needspace{10\baselineskip}
\subsection{Two actions on the Fermat threefold}\label{subsec:fermatactions}

Let $X\subset\PP^4_\C$ be the Fermat threefold $\sum_{i=0}^4x_i^3=0$.
Consider two actions of $A=\mu_3\times\mu_3$ on $X$ given by
\[
 \rho_+(a,b)=\operatorname{diag}(a,a,b,b,1),\qquad
 \rho_-(a,b)=\operatorname{diag}(1,b,b^2,a,ab).
\]
Both actions are free where all five coordinates are nonzero.

\begin{proposition}\label{prop:fermatactions}
For $\rho_+$ the whole group admits an equivariant ambient
retraction. For $\rho_-$ every proper subgroup admits one, but
there is no $A$-equivariant rational map $\PP^4\dashrightarrow X$.
\end{proposition}
\begin{proof}
Over a field $L$ containing $\C$, the twist for $\rho_+$ by the
cube classes of $s,t\in L^\times$ is
\[
             s(x_0^3+x_1^3)+t(x_2^3+x_3^3)+x_4^3=0 .
\]
Both binary cubics split over $L$, so Theorem~\ref{thm:blocks}
with $a=2$, $m=1$ and $M=0$ gives retract rationality of every
such twist. Theorem~\ref{thm:equivariant} proves the assertion
for $\rho_+$.

Every nontrivial proper subgroup of $A$ is generated by a single
element $(a,b)$. If $b=1$, the entries of $\rho_-(a,b)$ have
multiplicities $(3,2)$. Otherwise $1,b,b^2$ are distinct and
$a,ab$ are two different members of this triple. The multiplicities
are then $(2,2,1)$. In either case we can group four entries into
two pairs of equal entries. Permuting coordinates and dividing
by the fifth entry puts the generator in the projective image of
$\rho_+$. The retraction for $\rho_+$ therefore gives one for
the chosen subgroup.

For the whole group the five characters of $\rho_-$ are distinct.
The only $A$-fixed points of $\PP^4$ are the coordinate points,
and none lies on $X$. An $A$-equivariant rational map
$\PP^4\dashrightarrow X$ would give a fixed point on $X$ by
the going-down theorem of Koll\'ar and Szab\'o
\cite[Appendix, Proposition~A.2]{RY}.
\end{proof}

In particular the Fermat threefold admits no ambient retraction
equivariant under its full automorphism group.

\Needspace{11\baselineskip}
\subsubsection{A twist without rational points.}
Over $K=\C((s))((t))$ take the $A$-torsor given by
$u^3=s$ and $v^3=t$. For $\rho_-$ the twist has equation
\[
                 x_0^3+t x_1^3+t^2 x_2^3+s x_3^3+st x_4^3=0 .
\]
Use the rank-two valuation given by the $t$-adic order followed by
the $s$-adic order of the leading coefficient. The five coefficients
have distinct values modulo $3\Z^2$. At any point of $\PP^4(K)$
exactly one nonzero term has least value, so the sum cannot vanish.

The values of $s,t$ form a basis of $\Z^2$, so their cube classes
are independent and $K(\sqrt[3]{s},\sqrt[3]{t})/K$ has group
$A(\C)$. Over each of the four cubic intermediate fields the
torsor reduces to a subgroup of order three. Twisting its
equivariant retraction gives retract rationality over that field.

\Needspace{10\baselineskip}
\section{Fermat twists over Laurent series fields}\label{sec:laurent}

The last twist of the Fermat threefold has no rational point.
For the fourfold of Theorem~\ref{thm:fourfold} the twisting group
fixes a plane cubic pointwise. We shall use this curve twice.
First we move rational points to it by tangent lines. We then
use its generic point to distinguish two zero-cycles on the twist.

\subsection{A family of twists}\label{subsec:family}

Let $r\geq2$, put $K=\C((t_1))\cdots((t_r))$ and write
$t^a=\prod_i t_i^{a_i}$. Set $I=\{0,1\}^r\setminus\{0\}$ and consider
the smooth cubic of dimension $2^r$ over $K$ given by
\[
       X\colon\quad f(x)+\sum_{a\in I}t^a y_a^3=0,\qquad
                   f(x)=x_0^3+x_1^3+x_2^3 .
\]
Let $E/\C$ be the plane cubic $f=0$ with origin $o=[1:-1:0]$.
We identify $E_K$ with the plane section $y=0$ of $X$.

For $r=2$ write $t_1=s$ and $t_2=t$. Omitting the variable with
coefficient $st$ gives the threefold $f(x)+su^3+tv^3=0$.
Colliot-Th\'el\`ene \cite[Theorem~4.1]{CTfields} proved that this
threefold fails to be universally $\CH_0$-trivial. Including $st$
gives all four vertices of the square $\{0,1\}^2$. Their differences
fill $\mathbf F_3^2$. In higher dimensions the same property of the
vertices of the cube will give the sufficiency of the degree condition.

\begin{theorem}\label{thm:fixedcube}
For a finite extension $L/K$, the cubic $X_L$ is retract rational
if and only if $3\mid[L:K]$. The same criterion holds for universal
$R$-triviality and for universal $\operatorname{CH}_0$-triviality.

For every algebraic extension $L/K$ one has
\[
              X(L)/R=\{*\},\qquad
              \deg\colon\operatorname{CH}_0(X_L)\xrightarrow{\ \sim\ }\Z .
\]
These two conclusions persist after adjoining independent variables
to $L$. Over $K(E)$, however, the generic point $P$ of $E$ gives
a class $[P]-[o]$ of order three in $\operatorname{CH}_0(X_{K(E)})$.
\end{theorem}

The proof has two parts. The first uses the valuation on $K$ to
treat algebraic extensions. In the second we show that the generic
point of $E$ and the flex $o$ have different classes on $X$.

\Needspace{9\baselineskip}
\subsection{Rational points over algebraic extensions}

\begin{lemma}\label{lem:cubeclasses}
Let $L/K$ be finite. The map
\[
           K^\times/K^{\times3}\longrightarrow L^\times/L^{\times3}
\]
has nonzero kernel if and only if $3\mid[L:K]$. In this case
$X_L$ is retract rational.
\end{lemma}
\begin{proof}
The composed valuation on $K$, starting
with the order in $t_r$, extends uniquely to a henselian valuation
$v$ on $L$ with residue field $\C$. Applying the degree formula
at each successive complete discrete valuation gives
\[
         \Gamma_K=\Z^r\subset\Gamma_L,\qquad
                     [\Gamma_L:\Gamma_K]=[L:K].
\]
Every unit of either valuation ring is a cube by Hensel's lemma.
Thus restriction on cube classes is the inclusion of these
two lattices reduced modulo three. Its determinant before
reduction is $\pm[L:K]$, proving the first assertion.

If $3\mid[L:K]$, write a nonzero kernel vector as a difference
of two vertices of $\{0,1\}^r$. This is possible coordinate by
coordinate over $\mathbf F_3$. The two corresponding coefficients
agree up to cubes. Since the coefficient $1$ already occurs three
times, we obtain two disjoint pairs of equal coefficients after
rescaling, even if one vertex is zero. The two binary cubics
split, so Theorem~\ref{thm:blocks} applies.
\end{proof}

\Needspace{9\baselineskip}
\begin{lemma}\label{lem:movetoflex}
For every algebraic extension $L/K$, every point of $X(L)$ is
$R$-equivalent to $o$.
\end{lemma}
\begin{proof}
Each point is defined over a finite extension, so we can assume
$L/K$ finite. If $3\mid[L:K]$, apply Lemma~\ref{lem:cubeclasses}
and Theorem~\ref{thm:criterion}. Otherwise the map on cube classes
is injective. At a point $p=[x:y]\in X(L)$ the least value among
the nonzero terms must occur at least twice. The values of the $t^a$
are distinct and nonzero modulo $3\Gamma_L$, so only terms of $f$
can attain this minimum. Scale so that $\min_i v(x_i)=0$.
Then each $t^a y_a^3$ has positive value and $x$ reduces to a
point $q\in E(\C)$.

We seek $b\in E(L)$ with $p\in T_bX$, or equivalently
$\sum_i b_i^2x_i=0$. Among the four solutions of $-2c=q$
in $E(\C)$ choose one distinct from $q$. The tangent at $c$
cuts out $2c+q$ and is transverse to $E$ at $q$. Thus $c$ is
a simple zero of the reduced equation on $E$. Indeed, the
derivative in the tangent direction represented by $q$ is
$2\sum_i c_i q_i^2\ne0$, since $c\notin T_qE$.
Hensel's lemma lifts $c$ to the required $b$.

The $x$-coordinates of $p$ reduce to $q$ and $b$ reduces to
$c\ne q$, so $p\ne b$. If $bp\subset X$, this line joins the two
points. Otherwise $bp$ cuts out $2b+p$. The line joining $b$ to a
$y$-coordinate point cuts out $3b$. In the pencil spanned by these two tangents,
the residual point gives a link from $p$ to $b$ by
\eqref{eq:residual} and properness.

It remains to join $b$ to $o$. Choose $b'\in E(L)$ with $3b'=b$
and $2b'\ne o$. Indeed, the nine solutions of $3b'=c$ on the
residue curve lift by \'etaleness and Hensel's lemma, and at
most one lift is killed by two. The same construction with the tangent to $E$
at $b'$ gives $b'\sim_R-2b'$. The secant involution with centre $-b'$ is
defined at both endpoints. Applying it to the link and extending
by properness gives $o\sim_R3b'=b$.
\end{proof}

Applying Lemma~\ref{lem:movetoflex} over the residue fields of
closed points and pushing down gives $\CH_0(X_L)\simeq\Z$ as in
Corollary~\ref{cor:diagonal}.

A point over $L(u)$ extends by properness to a morphism
$\PP^1_L\to X_L$. After base change to $L(u)$ this morphism
joins the point to its value at zero. The map
$\operatorname{CH}_0(X_L)\to\operatorname{CH}_0(X_{L(u)})$ is
surjective by homotopy invariance and localization on
$X_L\times\mathbf A^1$. Iteration and passage to the limit give
both assertions for any set of independent variables.

\Needspace{10\baselineskip}
\subsection{Specialization of two fixed points}\label{subsec:fixed}

To distinguish $P$ and $o$ on the twist, we specialize a putative
relation one parameter at a time. Each parameter contributes the
first Chern class of a character line bundle. We give the argument
also for exponents other than three, since we shall use it for an
involution in \S\ref{sec:klein}.

Let $k$ contain $\C$ and let $G=\mu_e^r$, with $e\geq2$, act on a smooth
projective $k$-variety $Z$ of dimension $n\geq1$. Take $N>n$ and
let $G$ act by scalars in the respective factors of
$U=\prod_{i=1}^r(\mathbf A^N\setminus\{0\})$. Form the mixed quotient
of Edidin and Graham \cite{EG}
\[
              W=(Z\times U)/G\longrightarrow B=U/G .
\]
Write $T_i$ for the first Chern class of the line bundle on $B$
associated with the $i$th coordinate character, and for its pullbacks.
Each fixed point $P\in Z(k)$ gives a section $P_B$ of $W\to B$.

\begin{lemma}\label{lem:fixedspecialization}
Let $Y$ be the twist of $Z$ over $F=k((t_1))\cdots((t_r))$ by
the torsor $s_i^e=t_i$. If two $G$-fixed points $P,Q\in Z(k)$
have the same class in $\operatorname{CH}_0(Y)$, then
\[
     [P_B]-[Q_B]=\sum_{i=1}^r T_i\alpha_i
       \quad\text{in }\operatorname{CH}^n(W),\qquad
                  \alpha_i\in\operatorname{CH}^{n-1}(W).
\]
\end{lemma}
\begin{proof}
Let $G$ act on $s_i$ by the $i$th character. For $0\leq d\leq r$ set
\[
     D_d=k((s_1))\cdots((s_d)),\qquad
     W_d=(Z\times U\times\operatorname{Spec}D_d)/G .
\]
Thus $D_0=k$ and $W_0=W$. At the other end $D_r^G=F$ and
$Y=(Z\times\operatorname{Spec}D_r)/G$. Forgetting $U$ exhibits
$W_r$ as an open in a vector bundle over $Y$. By flat pullback
the difference of the cycles given by $P$ and $Q$ vanishes on $W_r$.

Write $I_T=(T_1,\ldots,T_r)$. We construct specialization maps
\[
       \CH^*(W_d)/I_T\longrightarrow\CH^*(W_{d-1})/I_T .
\]
Consider the regular scheme
\[
     \mathcal V_d=
     (Z\times U\times\operatorname{Spec}D_{d-1}[[s_d]])/G
        \quad\text{over }\operatorname{Spec}(D_{d-1}^G[[t_d]]) .
\]
The quotient map is \'etale since $G$ acts freely on $U$. The
generic fibre is $W_d$ and the \emph{reduced} special fibre is the
Cartier divisor $W_{d-1}$ defined upstairs by $s_d=0$. Write
$i\colon W_{d-1}\hookrightarrow\mathcal V_d$ for its inclusion.

\Needspace{7\baselineskip}
As in the usual specialization argument \cite[\S20.3]{Ful},
lift a class from the generic fibre by closure and pull back
by $i$. Here $\operatorname{div}(t_d)=eW_{d-1}$, so it is the
multiple fibre that is principal. The normal line of the reduced
fibre is associated with the $d$th character. By localization two
lifts differ by $i_*\beta$, and self-intersection gives
\[
                        i^*i_*\beta=T_d\beta .
\]
The result is therefore independent of the lift modulo $I_T$.
Since the character bundles extend over $\mathcal V_d$, the
map also respects $I_T$ on the source.

The closures of the fixed point cycles meet the reduced fibre
with multiplicity one, since $s_d$ is a parameter on each closure
upstairs. The maps therefore carry the difference at stage $d$
to the difference at stage $d-1$. Iterating proves the lemma.
\end{proof}

\Needspace{9\baselineskip}
\subsection{The generic point of the plane cubic}\label{subsec:genericcurve}

\begin{proof}[Proof of Theorem~\ref{thm:fixedcube}]
By Lemmas~\ref{lem:cubeclasses} and~\ref{lem:movetoflex} and the
discussion following them, it remains to prove nonvanishing,
compute the order of $[P]-[o]$ and deduce the necessity of the
degree condition.

Put $k=\C(E)$ and $F=k((t_1))\cdots((t_r))$.
Comparing successive Laurent coefficients shows that elements of
$k$ linearly independent over $\C$ remain so over $K$ in $F$.
Thus $K(E)$ embeds in $F$. It suffices to prove that $z=[P]-[o]$ on $E_k$
has nonzero image in $\operatorname{CH}_0(X_F)$.

The image of $z$ in $E(k)/3E(k)$ is nonzero. Otherwise
multiplication by three on $E$ would have a rational section,
contrary to its degree nine. Choose a linear functional on
this quotient taking $z$ to one. Subtracting the degree times
$[o]$ first gives a homomorphism
\[
          \lambda\colon\Pic(E_k)\longrightarrow\mathbf F_3,\qquad
          \lambda(z)=1,\qquad \lambda(\Pic(E))=0 ,
\]
where the last equality follows from divisibility of $E(\C)$.

Let $Z$ be the complex Fermat cubic obtained by setting all $t_i=1$.
Let $G=\mu_3^r$ fix the $x_i$ and act on $y_a$ by the character
$a$. The twist by $s_i^3=t_i$ has equation $X$ in the invariant
coordinates $x_i$ and $y_a/\prod_i s_i^{a_i}$. Put $m=|I|$.
Then $E$ has codimension $m$ in $Z$. Use the notation of
Lemma~\ref{lem:fixedspecialization} for $Z_k$ and write
$j\colon E_k\times B\hookrightarrow W$ for the inclusion.
If $z$ vanishes on $X_F$, the lemma gives
\begin{equation}\label{eq:cubeobstruction}
       j_*(z\times[B])=\sum_{i=1}^r T_i\alpha_i
       \quad\text{in }\operatorname{CH}^{m+1}(W),\qquad
                  \alpha_i\in\operatorname{CH}^m(W).
\end{equation}

\Needspace{6\baselineskip}
\subsubsection{Restriction to cubic surfaces.}
Each factor of $B$ is obtained from the line bundle
$\OO_{\PP^{N-1}}(-3)$ by removing its zero section.
The projective bundle formula and localization therefore give,
in codimensions less than $N$,
\[
  \operatorname{CH}^*(E_k\times B)=
  \operatorname{CH}^*(E_k)[T_1,\ldots,T_r]/(3T_1,\ldots,3T_r).
\]
For $\alpha\in\CH^m(W)$ let $p_\alpha$ be the homogeneous
polynomial of degree $m-1$ obtained by applying $\lambda$ to
the divisor coefficients of $j^*\alpha$. We claim that
$p_\alpha=0$ for every $\alpha$. The point is that each extra
coordinate $y_a$ forces one linear factor
$\ell_a=\sum_i a_iT_i$.

Indeed, $H=\ker a$ fixes pointwise the cubic surface $S_a$
cut out in $Z$ by $y_b=0$ for $b\ne a$. Hence restriction of
$j^*\alpha$ to $H$ factors through the surface via
\[
    \CH^m(W)\longrightarrow\CH^m(S_{a,k}\times(U/H))
              \longrightarrow\CH^m(E_k\times(U/H)).
\]
On the character variables this restriction imposes just
$\ell_a=0$. To see this, choose an index $\nu$ with $a_\nu=1$.
Omitting the $\nu$th coordinate identifies $H$ with the product
of the other $r-1$ copies of $\mu_3$. Accordingly, $U/H$ is a
rank-$N$ vector bundle with its zero section removed over the
product of the other $r-1$ factors of $B$. Removing this section
does not change Chow groups in codimensions below $N$, also
after taking the product with $S_{a,k}$ or $E_k$. Thus the other
variables remain independent modulo three, and
$T_\nu=-\sum_{i\ne\nu}a_iT_i$.

All divisor coefficients now come from $\Pic(S_{a,k})$. They
are defined over $\C$, since $S_a$ is the blowup of the plane
in six complex points. Hence $p_\alpha$ vanishes modulo $\ell_a$.
Distinct nonzero binary vectors are nonproportional over
$\mathbf F_3$. Thus $p_\alpha$ is divisible by the product of
$m$ distinct linear factors and has degree at most $m-1$.
This proves the claim.

Now pull back \eqref{eq:cubeobstruction} by $j$ and apply
$\lambda$ to the divisor coefficients. The coordinates $y_a$
cut out $E$ in $Z$, so $c_m(N_j)=\prod_{a\in I}(h+\ell_a)$,
where $h=c_1(\OO_E(1))$. Since $zh=0$ on the curve and
$\lambda(z)=1$, self-intersection gives
\[
       \prod_{a\in I}\ell_a=\sum_{i=1}^r T_i p_{\alpha_i}=0 ,
\]
a contradiction in $\mathbf F_3[T_1,\ldots,T_r]$.

The class $[P]-[o]$ over $K(E)$ vanishes after adjoining
$\sqrt[3]{t_1}$ by Lemma~\ref{lem:cubeclasses} and
Corollary~\ref{cor:diagonal}. It therefore has order three by
transfer. If $L/K$ is finite
and $X_L$ is universally
$\operatorname{CH}_0$-trivial, the class vanishes over $L(E)$.
Geometric integrality gives $[L(E):K(E)]=[L:K]$, so transfer
forces $3\mid[L:K]$. Theorem~\ref{thm:criterion} and
Corollary~\ref{cor:diagonal} complete the proof.
\end{proof}

\Needspace{6\baselineskip}
\begin{remark}
For the threefold $f(x)+su^3+tv^3=0$ the argument gives, in addition
to the nonvanishing result of \cite[Theorem~4.1]{CTfields}, a single
$R$-class over every algebraic extension and an explicit class
$[P]-[o]$ of order three over $K(E)$. Indeed, over a finite extension,
either two of $1,s,t$ agree up to cubes, giving two split pairs,
or the tangent argument of Lemma~\ref{lem:movetoflex} applies.
The two forms $T_1,T_2$ in the nonvanishing argument are still
nonproportional. Only the sufficiency of $3\mid[L:K]$ used all
four vertices.
\end{remark}

\Needspace{10\baselineskip}
\subsection{Retractions for proper subgroups}\label{subsec:proper}

We return to the action defining $X$. Its fixed curve gives a
point on every twist and supplies the obstruction to a retraction.
\begin{corollary}\label{cor:fixedcube}
On the complex Fermat cubic $Z$ let $G=\mu_3^r$ fix the $x_i$
and act on $y_a$ by the character $a\in I$. Then $Z$ is rational,
$Z^G=E$ and every $G$-twist is unirational.
Every proper subgroup admits an equivariant ambient retraction
onto $Z$. The full group admits none. There is no $G$-equivariant
integral decomposition of the diagonal, and the action is not
stably linearizable.
\end{corollary}

\begin{proof}
Pair the $2^r+2$ coordinates. Imposing the ratio $-1$ in every
pair, or $-\zeta$ in every pair for a primitive cube root $\zeta$,
gives two disjoint linear spaces of half the dimension of $Z$.
A general line joining the two spaces meets $Z$ in three
distinct points, as is already the case for the coordinate
line of a single pair. Taking the third point gives a birational
parametrization. Indeed the underlying vector spaces are
complementary, so the two endpoints are recovered by projection.

The weights include zero and a basis, so the action is generically
free. Each nonzero weight occurs once and the corresponding
coordinate point misses $Z$. Thus $Z^G=E$. The flex $o$ gives a
point on every twist, so all twists are unirational by
Koll\'ar's theorem \cite[Theorem~1]{Kollar}.

For a proper subgroup $H$ choose a nonzero character trivial on
$H$. Writing it as a difference of two binary vectors gives two
weights that coincide on $H$. Together with the three original
zero weights this gives two disjoint pairs of equal weights.
On any $H$-twist, coordinates of the same weight can be divided
by the same Kummer scalar. We again obtain two split binary
cubics, so Theorems~\ref{thm:blocks} and~\ref{thm:equivariant} apply.

For $G$ itself, the twist $X$ by $s_i^3=t_i$ is not universally
$\CH_0$-trivial by Theorem~\ref{thm:fixedcube}. Thus it admits no
integral decomposition of the diagonal by the observation after
Corollary~\ref{cor:diagonal}. By \S\ref{subsec:generic} this rules
out an equivariant decomposition on $Z$, and with it both an
equivariant retraction and stable linearizability.
\end{proof}

\begin{mainproof}{Theorem}{thm:fourfold}
Take $r=2$ in Theorem~\ref{thm:fixedcube}, with
$(y_{(1,0)},y_{(0,1)},y_{(1,1)})=(u,v,w)$. After adjoining
cube roots of $s$ and $t$ we obtain the rational Fermat fourfold
of Corollary~\ref{cor:fixedcube}. This gives geometric rationality
and completes the proof.
\end{mainproof}

Let $Z_{\mathrm{gen}}/F$ be the twist of $Z$ by the generic torsor
of a generically free linear representation of $G$. Write $\eta$
for its generic point and $L=F(Z_{\mathrm{gen}})$. The class
$[\eta]-[o]$ in $\CH_0((Z_{\mathrm{gen}})_L)$ has order three.
Indeed, every subgroup of index three admits an equivariant
retraction by Corollary~\ref{cor:fixedcube}. Transfer from any
one of them as in \S\ref{subsec:generic} kills the class by
three. If it vanished, localization as in
Corollary~\ref{cor:diagonal} would give an integral decomposition
on $Z_{\mathrm{gen}}$, hence an equivariant one on $Z$ by
\cite[Theorem~4.4]{KT}, a contradiction.

\Needspace{9\baselineskip}
\subsection{Surfaces on the fourfold}\label{subsec:surfaces}
Return to $r=2$, so $K=\C((s))((t))$ and
\[
       X\colon\quad x_0^3+x_1^3+x_2^3+su^3+tv^3+st w^3=0 .
\]
The degree of a finite extension determines whether $X$ becomes
retract rational. To decide whether it acquires a plane we need
to know which elements become cubes.

For $d\in\{s,t,st,s/t\}$ put $K_d=K(\sqrt[3]{d})$. These are the
four cubic subfields of $K(\sqrt[3]s,\sqrt[3]t)$ over $K$. For
every finite $L/K$ we have
\[
          3\mid[L:K]\quad\Longleftrightarrow\quad
          K_d\subseteq L\ \text{for some }d\in\{s,t,st,s/t\}.
\]
Indeed, the classes of $s,t,st,s/t$ span the four lines in
$K^\times/K^{\times3}\simeq\mathbf F_3^2$. Apply
Lemma~\ref{lem:cubeclasses} to the restriction map.

Over $K_s$ or $K_t$ the six coefficients form three equal pairs
up to cubes. For the other two fields we use the following
fourfolds, defined for $a\in k^\times$ over any $k\supseteq\C$.
\[
\begin{aligned}
 Y_a&\colon\quad x_0^3+x_1^3+x_2^3+x_3^3+a y^3+a^2 z^3=0,\\
 Z_a&\colon\quad x_0^3+x_1^3+x_2^3+a(y_0^3+y_1^3)+a^2 z^3=0 .
\end{aligned}
\]
Modulo cubes, $t$ equals $s^2$ over $K_{st}$ and $s$ over
$K_{s/t}$. Thus $X_{K_{st}}\simeq Y_s$ and $X_{K_{s/t}}\simeq Z_s$.
In both fields $s$ remains a noncube by Kummer theory.

On the complex Fermat fourfold $W$, restrict the action of
Corollary~\ref{cor:fixedcube} to the subgroups
$\xi\mapsto(\xi,\xi^{-1})$ and $\xi\mapsto(\xi,\xi)$.
After permuting coordinates the two $\mu_3$-actions have weights
\[
       \rho_Y\colon (0,0,0,0,1,2),\qquad
       \rho_Z\colon (0,0,0,1,1,2).
\]
Twisting by $w^3=a$ gives $Y_a$ and $Z_a$, respectively. To obtain
invariant coordinates, divide each coordinate of weight $j$ by $w^j$.

\Needspace{10\baselineskip}
\begin{proposition}\label{prop:surfaces}
For a finite extension $L/K$ the following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $X_L$ contains a surface over $L$ of degree prime to three.
\item $X_L$ contains an $L$-plane.
\item At least one of $s,t$ is a cube in $L$.
\end{enumerate}
In this case $X_L$ is rational. Otherwise the degrees of
codimension-two cycles on $X_L$ form $3\Z$.
\end{proposition}

\begin{proof}
In case \textup{(iii)} three pairs of equal coefficients up to cubes
give two disjoint planes and hence rationality as in
Corollary~\ref{cor:fixedcube}. A plane has degree one.

Suppose neither $s$ nor $t$ is a cube in $L$. If their classes
are independent, pass to $L(\sqrt[3]{st})$. The class of $s$
remains nonzero by Kummer theory, and degrees are unchanged.
We are left with equal or opposite classes, hence with $Z_s$ or $Y_s$.

Put $M=L(\sqrt[3]s)$. A surface defined over $L$ on either twist
gives an $M$-point of the Hilbert scheme of $W$. The composed
valuation extends uniquely to $M$ with residue field $\C$.
Properness for the given Hilbert polynomial gives a unique
limit of the same degree. Since
$\operatorname{Gal}(M/L)$ acts trivially on the residue field
and through all of $\mu_3$ on the coordinates, the limit is
invariant under the corresponding action, as is its fundamental
cycle with multiplicities. Components permuted in triples
contribute a multiple of three. It remains to treat
an invariant integral surface $S\subset W$.

For $\rho_Y$ the fixed locus is the cubic surface $S_0$ in the
weight-zero space. If $S\ne S_0$, cut $S$ by two general hyperplanes
in the weight-zero coordinates. Their linear system has finite
base locus on $W$, so the intersection is proper. The two cuts
miss $S\cap S_0$, which has dimension at most one. The resulting
points occur in orbits of three with equal multiplicities.

For $\rho_Z$ the fixed locus consists of a plane cubic $E$ in
the weight-zero space and three points on the weight-one line.
First cut by a general hyperplane in the two weight-one coordinates.
It avoids the three points. The base locus is a cubic surface,
so if it contains $S$ we are done. Otherwise remove from the
resulting curve cycle all copies of $E$, each of degree three.
The remaining cycle has only finitely many fixed points, all on
$E$. A general hyperplane in the weight-zero coordinates avoids
them and cuts the cycle properly. Indeed, on the first hyperplane
the vanishing of all weight-zero coordinates leaves a binary
cubic with a nonzero $z^3$ term. Again the intersection points
occur in orbits of three.

Thus every surface has degree divisible by three, and a linear
section has degree three.
\end{proof}

\Needspace{10\baselineskip}
\subsection{Stable rationality of the two twists}\label{subsec:stable}

Over $K_{st}$ and $K_{s/t}$ there is a retraction but no plane.
We can state the remaining question of stable rationality entirely
over $\C$.

\begin{proposition}\label{prop:twotwists}
The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every finite $L/K$, the fourfold $X_L$ is stably rational
if and only if $3\mid[L:K]$.
\item $Y_s$ over $K_{st}$ and $Z_s$ over $K_{s/t}$ are stably rational.
\item Both $\rho_Y$ and $\rho_Z$ are stably linearizable.
\end{enumerate}
Fix either family $V=Y$ or $V=Z$ and an integer $m\geq0$.
If $V_a\times\PP^m$ is rational over some finite $L/K$ for a
noncube $a\in L^\times$, then $V_b\times\PP^m$ is rational over
every $k\supseteq\C$ for every $b\in k^\times$.
\end{proposition}

\begin{proof}
Stable rationality implies retract rationality, so
Theorem~\ref{thm:fixedcube} forces $3\mid[L:K]$. Conversely,
if $3\mid[L:K]$ then $L$ contains some $K_d$. Since $X$ is
rational over $K_s$ and $K_t$ by Proposition~\ref{prop:surfaces},
this gives \textup{(i)}$\Leftrightarrow$\textup{(ii)}.

By Duncan and Reichstein \cite[Theorem~1.1(d)]{DR}, stable
linearizability amounts to stable rationality of all twists
by $w^3=b$ over all $k\supseteq\C$. Since $s$ is a noncube in
both fields in \textup{(ii)}, it suffices to prove the last assertion.

Take $L,a$ as in the last assertion. We can write
$L=\C((p))((q))$ as a $\C$-field. Indeed, the residue field
for the extension of the $t$-adic valuation is a finite extension
of $\C((s))$, hence is $\C((p))$ for a uniformizer $p$.
Lifting a primitive element by Hensel's lemma gives a coefficient
field containing $\C((s))$. Take $q$ to be a uniformizer of $L$.

By Hensel's lemma $a\equiv p^i q^j$ modulo cubes. Since $a$
is a noncube, choose integers $e,f$ with $ie+jf\equiv1\pmod3$.
For $b\in k^\times$ the embedding
\[
   L\lhook\joinrel\longrightarrow k((u))((v)),\qquad
            p\longmapsto b^e u^3,\qquad q\longmapsto b^f v^3
\]
carries the class of $a$ to that of $b$. It is defined by
substitution first in the coefficients in $\C((p))$ and then in
the series in $q$. Thus $V_b\times\PP^m$ is rational over
$k((u))((v))$. Apply the specialization theorem of Kontsevich
and Tschinkel \cite[\S3]{KoT} to the constant smooth proper models
of $V_b\times\PP^m$ and $\PP^{4+m}$, first in $v$ and then in $u$.
They are therefore birational over $k$.
\end{proof}

\begin{question}\label{q:stable}
Which of the two actions $\rho_Y$ and $\rho_Z$ on the complex
Fermat fourfold are stably linearizable?
\end{question}

\Needspace{10\baselineskip}
\section{Twists of the Klein threefold}\label{sec:klein}

Let $X$ be the complex Klein threefold and let
$G=\operatorname{Aut}(X)\simeq\operatorname{PSL}_2(\mathbf F_{11})$
by Adler's theorem \cite{Adler}. For a subgroup $H\leq G$ we
show that the diagonal admits an $H$-equivariant integral
decomposition precisely when $|H|$ is odd. For the obstruction
we use a curve fixed by an involution. For the converse we use
the equivariant retractions already constructed for subgroups
of order three.

\Needspace{10\baselineskip}
\subsection{An obstruction from a fixed curve}\label{subsec:klein}

\begin{proposition}\label{prop:klein}
The Klein threefold admits an equivariant ambient retraction for
each subgroup of order three and for no subgroup of even order.
In particular there is no $G$-equivariant ambient retraction.

For any involution the twist $X_t$ over $\C(t)$ by $s^2=t$
contains a line. If $D$ is the elliptic curve fixed by the
involution, then $\operatorname{CH}_0((X_t)_{\C(D)(t)})$ contains
a class of order two which remains nonzero over $\C(D)((t))$.
\end{proposition}

Write $J(D)$ for the Jacobian of a curve and $J(Z)$ for the
intermediate Jacobian of a cubic threefold. We use integral
singular cohomology unless otherwise indicated.

\Needspace{9\baselineskip}
\begin{lemma}\label{lem:fixedcurve}
Let $Z$ be a smooth complex cubic threefold with an involution
$\iota$. Suppose that a component $D$ of the fixed locus is a
curve of positive genus and that $\Hom(J(D),J(Z))=0$.
Let $Z_t$ be the twist over $\C(t)$ by $s^2=t$. For $o\in D(\C)$
and the generic point $P$ of $D$ we have
\[
            [P]-[o]\ne0\quad\text{in}\quad
            \operatorname{CH}_0\bigl((Z_t)_{\C(D)((t))}\bigr).
\]
\end{lemma}

\begin{proof}
Use the notation of Lemma~\ref{lem:fixedspecialization} with
$U=\mathbf A^4\setminus\{0\}$ and the sign action. Over $\C$ put
\[
   B=U/\{\pm1\},\qquad W=(Z\times U)/\langle\iota\rangle,\qquad
   i\colon D\times B\hookrightarrow W .
\]
Let $T=c_1(\mathcal L)$ for the sign line bundle. The correspondence
$z_W=(1\times i)_*((\Delta_D-D\times\{o\})\times[B])$ restricts
over $\C(D)$ to the difference of the two sections. If the two
points had equal classes on the twist, Lemma~\ref{lem:fixedspecialization}
would make this restriction divisible by $T$. Lifting the coefficient by
closure and applying localization gives
\begin{equation}\label{eq:fixeddiv}
       z_W=T\alpha+\Gamma\quad\text{in }\CH^3(D\times W),
       \qquad \alpha\in\CH^2(D\times W),
\end{equation}
where $\Gamma$ is supported over finitely many points of $D$.

\Needspace{8\baselineskip}
\subsubsection{The action on $H^1(D)$.}
Choose a primitive $u\in H^1(D)$. Apply \eqref{eq:fixeddiv}
to $u$ by integrating over $D$. The diagonal acts as the identity,
while $D\times\{o\}$ and $\Gamma$ act as zero. Thus
$i_*u=T\cdot\alpha_*u$ in $H^5(W)$, with pullbacks understood.

Restriction to a fibre gives an injection
$H^3(W)\hookrightarrow H^3(Z)$. Indeed, $B$ retracts onto
$\mathbf{RP}^7$, so $H^1(B)=H^3(B)=0$. Also $H^1(Z)=0$ and
the local system with fibre $H^2(Z)$ is constant, generated by
the hyperplane class. Hence every term of total degree three
with positive base degree vanishes in the Serre spectral sequence
of $W\to B$.

On this fibre the correspondence $\alpha$ induces a morphism
of Hodge structures $H^1(D,\Q)\to H^3(Z,\Q)(1)$, hence a
homomorphism $J(D)\to J(Z)$ up to isogeny. It vanishes by
hypothesis. Since $H^3(Z)$ is torsion free, the injection gives
$\alpha_*u=0$ integrally, and therefore $i_*u=0$.

Since $\iota$ acts by $-1$ in both normal directions,
$N_i=N_{D/Z}\boxtimes\mathcal L$. Self-intersection gives
\[
       i^*i_*u=c_2(N_i)u=\bigl(T^2+c_1(N_{D/Z})T\bigr)u=T^2u ,
\]
since $H^3(D)=0$. Now $B$ is $\OO_{\PP^3}(-2)$ with its zero
section removed and $\mathcal L$ is the pullback of
$\OO_{\PP^3}(-1)$. Thus $T^2$ generates $H^4(B)=\Z/2$ by the
Gysin sequence. By the K\"unneth formula $T^2u\ne0$, a contradiction.
\end{proof}

\Needspace{9\baselineskip}
\subsection{The involution and its quadratic twist}\label{subsec:involution}

\begin{proof}[Proof of Proposition~\ref{prop:klein}]
Proposition~\ref{prop:equivariance} treats the subgroups of order
three. For groups of even order it suffices to treat one involution,
since all involutions in $G$ are conjugate. Indeed their lifts to
$\SL_2(\mathbf F_{11})$ have square $-I$ and irreducible characteristic
polynomial $T^2+1$, so they are conjugate in $\GL_2(\mathbf F_{11})$.
The determinant on the centralizer is the surjective norm
$\mathbf F_{121}^\times\to\mathbf F_{11}^\times$, so we may choose
the conjugating matrix with determinant one.

\Needspace{9\baselineskip}
\subsubsection{The fixed elliptic curve.}
Put $\xi=\exp(2\pi i/5)$ and
$x_j=\sum_{r\in\Z/5\Z}\xi^{jr}u_r$. After division by five only
monomials of weight zero modulo five remain. Write $z=u_0$.
Rescaling $u_1,u_{-1}$ by reciprocal factors and similarly
$u_2,u_{-2}$ gives the equation $F=0$ with
\[
 \begin{aligned}
 F={}&z^3+czu_1u_{-1}+dzu_2u_{-2}\\
     &+p(u_1^2u_{-2}+u_{-1}^2u_2)
       +q(u_2^2u_1+u_{-2}^2u_{-1}),\\
 c={}&1+\sqrt5,\qquad d=1-\sqrt5,\qquad
       p^2=4-\sqrt5,\qquad q^2=4+\sqrt5 .
 \end{aligned}
\]
Indeed $c=2(1+\xi+\xi^{-1})$, and $d$ is obtained by replacing
$\xi$ by $\xi^2$. The coefficients of $u_1^2u_{-2}$ and
$u_{-1}^2u_2$ before rescaling are $2\xi+\xi^{-2}$ and its
conjugate, with product $4-\sqrt5$. The analogous product for
the other pair is $4+\sqrt5$. Scaling $u_1,u_2$ by $a,b$ multiplies
the first coefficient in each pair by $a^2/b,ab^2$, respectively.
The exponent matrix has determinant five, so over $\C$ we can
equalize both pairs simultaneously.

In these rescaled coordinates the involution
$u_r\leftrightarrow u_{-r}$ fixes the projective line of the
negative eigenspace. This line lies on $X$, since invariance
gives $F(v)=F(-v)=-F(v)$ for every vector $v$ in that eigenspace.
In the positive eigenspace, setting
$u_1=u_{-1}=x$ and $u_2=u_{-2}=y$ gives the fixed plane cubic
\[
           D\colon\quad z^3+czx^2+dzy^2+2px^2y+2qxy^2=0 .
\]
This curve is smooth since the fixed
scheme of an involution on a smooth complex variety is smooth.
Projection from $[z:x:y]=[0:1:0]$ gives a double cover of the
$[z:y]$-line with binary quartic
\[
                    q^2y^4-(cz+2py)(z^3+dzy^2).
\]
For its coefficients $(a_0,a_1,a_2,a_3,a_4)=(-c,-2p,4,-2pd,q^2)$,
the invariants of \cite[\S2]{Fis} are
\[
 \begin{aligned}
 I&=12a_0a_4-3a_1a_3+a_2^2=-200,\\
 J&=72a_0a_2a_4+9a_1a_2a_3-27a_0a_3^2-27a_1^2a_4-2a_2^3=-6500 .
 \end{aligned}
\]
Consequently
\[
                    j(D)=\frac{6912I^3}{4I^3-J^2}=\frac{8192}{11}.
\]
This rational number is not an algebraic integer, so $D$ has no
complex multiplication. By Roulleau
\cite[remark following Theorem~2 in the arXiv version]{Rou},
$J(X)$ is isomorphic as an abelian variety to $J_{11}^5$, where
$J_{11}=\C/\Z[(-1+\sqrt{-11})/2]$. A nonzero homomorphism from $J(D)$
to $J(X)$ would induce an isogeny onto one of the factors and force
complex multiplication. Thus $\Hom(J(D),J(X))=0$.

\Needspace{8\baselineskip}
\subsubsection{The quadratic twist.}
Let $P$ be the generic point of $D$ and choose $o\in D(\C)$.
The class $[P]-[o]$ on the twist over $\C(D)(t)$ remains
nonzero over $\C(D)((t))$ by Lemma~\ref{lem:fixedcurve}.
It vanishes after adjoining $\sqrt t$, since the twist then
becomes the Klein cubic, which is retract rational by
Theorem~\ref{thm:symmetry}. The composite of restriction and
pushforward is multiplication by two, so the class has order
two over both fields. The fixed line descends to $X_t$ over $\C(t)$,
while the class just constructed prevents universal $\CH_0$-triviality.
Corollary~\ref{cor:diagonal} excludes retract rationality of $X_t$,
and Theorem~\ref{thm:equivariant} excludes a retraction commuting
with the involution.
\end{proof}

\Needspace{11\baselineskip}
\subsection{Subgroups and the diagonal}\label{subsec:parity}

The involution accounts for the entire obstruction to the
equivariant diagonal. For a proper variety $Y$ write
$A_0(Y)=\ker(\deg\colon\CH_0(Y)\to\Z)$.

\begin{theorem}\label{thm:parity}
Let $H\leq\operatorname{Aut}(X)$ be a subgroup of the automorphism
group of the complex Klein threefold. Then $X$ admits an
$H$-equivariant integral decomposition of the diagonal if and
only if $|H|$ is odd.

Every $H$-twist $Y/F$ with $F\supseteq\C$ has a zero-cycle
of degree one. For every extension $L/F$,
\[
                       \gcd(2,|H|)\,A_0(Y_L)=0 .
\]
If $Y$ is the twist by the generic torsor of a generically free
linear representation of $H$, then for every zero-cycle $z$ of
degree one on $Y$ the class $[\eta_Y]-z_{F(Y)}$ in
$\CH_0(Y_{F(Y)})$ has order $\gcd(2,|H|)$.
\end{theorem}

\begin{proof}
The action lifts to Adler's five-dimensional representation, so
$Y$ is a smooth cubic in $\PP^4_F$. By Auel, Colliot-Th\'el\`ene
and Parimala \cite[Proposition~2.1]{ACTP}, we have $18A_0(Y_L)=0$
for every $L/F$.

Take a Sylow $3$-subgroup $P$ of $H$ and put $m=[H:P]$.
Since $|G|=660=2^2\cdot3\cdot5\cdot11$, $P$ is trivial or has
order three. In either case the Klein cubic admits a
$P$-equivariant retraction by Proposition~\ref{prop:equivariance}.
Every $P$-twist is therefore universally $\CH_0$-trivial.

Transfer from $P$ as in \S\ref{subsec:generic} gives both a
zero-cycle of degree $m$ on $Y$ and $mA_0(Y_L)=0$ for all $L/F$.
A general $F$-line in $\PP^4_F$ cuts out a zero-cycle of degree
three. Since $3\nmid m$, an integral combination of these
cycles has degree one. The two annihilators give
the asserted bound, since $\gcd(18,m)=\gcd(2,|H|)$.

The action of $H$ is generically free since it is faithful and
$H$ is finite. By \cite[Theorem~4.4]{KT}, the equivariant
diagonal decomposes integrally if and only if the diagonal of
every twist does, or equivalently if that of the generic twist does.

For odd $|H|$ the degree map on every $\CH_0(Y_L)$ is an
isomorphism, so localization gives the decomposition. For even
$|H|$ choose an involution $\iota\in H$. Inducing the torsor
$s^2=t$ from $\langle\iota\rangle$ to $H$ gives the twist $X_t$
of Proposition~\ref{prop:klein}, whose class of order two
precludes a decomposition. This proves the criterion.

Finally, let $Y$ be the generic twist and $z$ any zero-cycle
of degree one. If $|H|$ is even, $[\eta_Y]=z_{F(Y)}$ would
give a decomposition with constant term $[Y]\times z$ by
localization. Thus $[\eta_Y]-z_{F(Y)}$ is nonzero and has
order two by the bound above. For odd $|H|$ it vanishes.
\end{proof}

Ballard, Duncan and Zhang \cite[Theorem~1.1]{BDZ} prove that $X$
is $G$-equivariantly unirational. Restricting to $H$ and twisting
the dominant equivariant rational map from a representation
gives a dominant rational map from an affine space to $Y$.
Since $F$ is infinite, every such twist has an $F$-point. In
particular one may take $z=[y]$ for any $y\in Y(F)$ in
Theorem~\ref{thm:parity}.

\Needspace{9\baselineskip}
\subsubsection{The remaining subgroups.}
Up to conjugacy, the nontrivial odd-order subgroups other than
those of order three are
\[
                         C_5,\qquad C_{11},\qquad C_{11}\rtimes C_5 ,
\]
where $C_d$ denotes a cyclic group of order $d$. Indeed, if
$11\mid |H|$ and $|H|$ is odd, the number of Sylow $11$-subgroups
divides $15$ and is congruent to one modulo $11$. Thus $H$ lies
in the normalizer of a Sylow $11$-subgroup. In the action on
$\PP^1(\mathbf F_{11})$ this is the stabilizer of the unique
fixed point of that subgroup, conjugate to the group of maps
$x\mapsto ax+b$ with $a$ a nonzero square. It has order $55$.
Otherwise $|H|$ divides $15$. A group of order $15$ is cyclic,
whereas a semisimple element of $G$ has order dividing $5$ or $6$,
according as its eigenlines are split or conjugate. Finally,
Sylow conjugacy applies to the groups of prime order.

\begin{question}\label{q:klein}
For which of $C_5$, $C_{11}$ and $C_{11}\rtimes C_5$ does the
Klein threefold admit an equivariant ambient retraction?
\end{question}

A negative answer for any of these groups would give a smooth
cubic threefold over an extension of $\C$ that is universally
$\CH_0$-trivial and fails to be universally $R$-trivial. Indeed,
take the generic twist and apply Theorems~\ref{thm:parity}
and~\ref{thm:equivariant}. For $C_p$ with $p=5$ or $11$, it
suffices to take the twist by $w^p=t$ over $\C(t)$. This is the
generic torsor for the action on $\PP^1$ by multiplication of
one coordinate by a primitive $p$th root of unity
(Remark~\ref{rem:projective-test}).

\Needspace{10\baselineskip}
For $C_{11}$ take the diagonal action with weights
$(a_0,\ldots,a_4)=(1,9,4,3,5)$. Substituting $x_i=w^{a_i}u_i$
in the Klein equation and dividing by $w^{11}=t$ gives the twist
\[
 Y\colon\quad u_0^2u_1+t u_1^2u_2+u_2^2u_3+u_3^2u_4+u_4^2u_0=0
             \quad\text{over }\C(t).
\]
Thus Question~\ref{q:klein} for $C_{11}$ asks whether $Y$
is retract rational over~$\C(t)$.

One can see universal $\CH_0$-triviality of $Y$ directly. The line
$u_1=u_3=u_4=0$ gives a rational point and implies $2A_0(Y_L)=0$
for every extension $L/\C(t)$ by \cite[Proposition~2.1]{ACTP}.
Over $\C(w)$ the twist becomes the Klein threefold, which is
retract rational by Theorem~\ref{thm:symmetry}. Transfer along
the degree-eleven \'etale algebra $L\otimes_{\C(t)}\C(w)$
therefore gives $11A_0(Y_L)=0$. Thus $A_0(Y_L)=0$.

\appendix

\Needspace{18\baselineskip}
\section{Degrees of ambient retractions}\label{sec:degree}

The two bounds of Proposition~\ref{prop:bounds} use the same
configuration in opposite ways. Given a retraction, we join a
general ambient point to its image and study the two remaining
intersections of this line with the cubic. To construct a retraction
onto the Fermat threefold, we start with a pair of points on the
cubic and take the third point of their chord.

\subsection{The residual pair of a retraction}\label{sec:residualpair}

Let $X=\{F=0\}\subset\PP^4$ be a smooth complex cubic threefold.
Write an ambient retraction onto $X$ as a vector $R$ of degree-$d$
forms without a common factor. We first use the identity on $X$ to
bound the degrees of the coefficients of the residual quadratic.

On $X$, the ratios $R_i/z_i$ glue to a nonzero section of
$\OO_X(d-1)$. Since $H^1(\PP^4,\OO(d-4))=0$, the section lifts
to a form $g$ on $\PP^4$. Writing $f=F(z)$, we obtain
\[
             R=gz+fh,\qquad f\nmid g,\qquad \deg h=d-3 .
\]
The vectors $h,z$ span the line through $[z]$ and $[R]$,
since $[R]$ lies on $X$ and the general $[z]$ does not.
In particular $d\ge3$. The root $g/f$ of $F(h+tz)$ gives,
by Gauss's lemma since $ft-g$ is primitive,
\[
                F(h+tz)=(ft-g)(t^2+bt+c).
\]
Giving $t$ weight $d-4$ makes $h+tz$ homogeneous. Thus $b,c$
have degrees $d-4,2d-8$, with a coefficient of negative degree
necessarily zero. Complete the square by setting $s=t+b/2$ and
replacing $(h,g)$ by $(h-bz/2,g+bf/2)$. This preserves $R$ and
gives
\begin{equation}\label{eq:quadraticpair}
          F(h+sz)=(fs-g)(s^2-q),\qquad q=b^2/4-c .
\end{equation}
For $d\le5$ both $h$ and $q$ have degree at most two.
We first rule out a double residual point, then control the
images of the two points when they are distinct.

\Needspace{9\baselineskip}
\begin{lemma}\label{lem:polarsection}
For the generic point $z$ of $\PP^4$ there is no $y\in X(\C(\PP^4))$ with $z\in T_yX$.
\end{lemma}

\begin{proof}
Consider the two projections of the tangent incidence variety
\[
       X\xleftarrow{\ p\ }J=\{(y,z)\mid z\in T_yX\}
                 \xrightarrow{\ \pi\ }\PP^4 .
\]
Put $\xi=\pi^*c_1(\OO(1))$. A rational section of $\pi$ would
give, by closure, a codimension-two cycle $Z$ with
$\int_J[Z]\xi^4=1$. But $p$ is a $\PP^3$-bundle with relative
hyperplane class $\xi$, so the projective bundle formula gives
$[Z]=p^*\gamma$ modulo $\xi$ for a curve class $\gamma$ on $X$.
Since $\xi^5=0$ and $p_*(\xi^4)$ is the quadratic polar section
$P_F(y,z)=0$ for general $z$, we have
\[
       \int_J[Z]\xi^4=\int_X\gamma\,p_*(\xi^4)=2\deg\gamma .
\]
This excludes a section.
\end{proof}
\Needspace{9\baselineskip}
\subsubsection{Images of lines.}
Consider a rationally parametrized family of lines and a map
to $X$ given by forms of degree at most two. If the general line
is not contracted, its image is a line or a smooth conic. In
the latter case the plane of the conic cuts out a residual line
on $X$. Indeed, $X$ contains no plane since by Lefschetz every
divisor on $X$ has degree divisible by three.

In both cases the resulting line on $X$ is independent of the
general member. Indeed, the assignment gives a rational map
from the parameter space to the Fano surface of $X$, which
contains no rational curves. Its Albanese map is unramified
\cite[Chapter~5, Corollary~2.6, p.~213]{HuybrechtsCubic}, and
an abelian variety contains no rational curves.

\Needspace{6\baselineskip}
\begin{lemma}\label{lem:smallimagemap}
Let $V$ be $\PP^4$ or a smooth quadric fourfold in $\PP^5$. A rational map $V\dashrightarrow X$ given by forms of degree at most two has image of dimension at most one.
\end{lemma}

\begin{proof}
Use the affine charts $[1:x]$ on $\PP^4$ and $[1:x:B(x)]$ on
the quadric, with $x\in\mathbf A^4$ and $B$ a nondegenerate
quadratic form. The lines $x+tu$ have directions $[u]$ ranging
over $\PP^3$ or the smooth quadric surface $B(u)=0$, respectively.
Both parameter spaces are rational. In either case a rational
map contracting the general such line has zero differential
at a general point, since these directions span the tangent
space. Over $\C$ the map is therefore constant.

Let $\psi$ be the given map. We may assume the general line
maps to a conic, since otherwise $\psi$ is constant or its image
lies on a fixed line. Projecting from the fixed residual line
contracts each general conic, so the composite with $\psi$ is
constant. Thus the image lies in a single plane section of $X$.
\end{proof}

\Needspace{7\baselineskip}
\subsection{Excluding degrees at most five}

\makeatletter
\Hy@raisedlink{\hypertarget{proof:prop:bounds}{}}
\makeatother
\begin{proof}[Proof of the lower bound in Proposition~\ref{prop:bounds}]
Suppose $d\le5$. In \eqref{eq:quadraticpair}, $q=0$ would give
a rationally chosen point $[h]$ of tangency on a line through
$[z]$, contrary to Lemma~\ref{lem:polarsection}. Thus $q\ne0$
has degree $2d-8\in\{0,2\}$. The residual points are
\[
                         [h+\sqrt q\,z]\quad\text{and}\quad [h-\sqrt q\,z] .
\]
If $q$ is a square, both points are given by forms of degree
at most two. By Lemma~\ref{lem:smallimagemap} each traces out
a set of dimension at most one. Their join has dimension at
most three, yet it contains the general point $[z]$ of $\PP^4$.

\subsubsection{The auxiliary quadric.}
It remains to consider $d=5$ with $q$ a nonsquare quadratic form.
The residual points are now the two values of the map
\[
    Q=\{s^2=q(z)\}\subset\PP^5,\qquad
    \varphi\colon Q\dashrightarrow X,\quad [z:s]\mapsto[h(z)+sz].
\]
Their chords cover a dense open subset of $\PP^4$. In particular,
the image of $\varphi$ spans $\PP^4$ and has dimension at least
two. By Lemma~\ref{lem:smallimagemap}, the integral quadric $Q$
must be singular. Its vertex will supply a direction in which
we can reduce the degree of the map.

Fix a vertex point $[v:0]$. The lines joining it to points
of $Q$ are rationally parametrized, since projection from a
smooth point makes $Q$ rational. If the general such line were
not contracted, it would map to a conic with a fixed residual
line $L$ by the observation in \S\ref{sec:residualpair}, since
a fixed image line cannot span $\PP^4$.

The defining quadrics on each such line have no common zero,
since cancellation would lower the degree to at most one.
In particular $\varphi$ is defined at the vertex, and all these
conics would pass through $y=\varphi([v:0])$.
If $y\notin L$ their planes would all equal $\langle L,y\rangle$.
If $y\in L$ each plane section would be singular at $y$, so
all the planes would lie in $T_yX$. Either conclusion contradicts
the span of the image. Thus $\varphi$ contracts the general
line through the chosen vertex point.

Along a general vertex line the defining vector takes the form
\[
            h(z+tv)+s(z+tv)
            =h(z)+sz+t\bigl(dh_z(v)+sv\bigr)+t^2h(v) .
\]
Since the line is contracted, all nonzero coefficients represent
the same point. The linear coefficient $M=dh_z(v)+sv$ is
generically nonzero since $v\ne0$ and $Q$ spans $\PP^5$.
Thus $\varphi=[M]$. Its image spans $\PP^4$, so the five linear
forms in $M$ are independent. This makes $F(M)$ irreducible,
yet the equation of $Q$ divides it, a contradiction.
\end{proof}

\Needspace{10\baselineskip}
\subsection{A retraction of the Fermat threefold}\label{subsec:formula}

Write $F(x)=\sum_{i=0}^4x_i^3$ and $X=\{F=0\}$. Work over
$\Q(\zeta)$, with $\zeta$ a primitive cube root of unity, and put
$\sigma=\operatorname{diag}(\zeta,\zeta,\zeta,1,1)$. For a general
point $x\in X$ the three points $x,\sigma x,\sigma^2x$ lie on a
common secant. Thus the chord identity \eqref{eq:blockchord} gives
\[
                        \sigma\bigl(x*(\sigma x)\bigr)=x .
\]
It suffices to extend the unordered pair $\{x,\sigma x\}$ to a
pair of points on $X$ depending rationally on the ambient point.
Taking the third point of their chord and applying $\sigma$ will
then give the retraction.

\begin{lemma}\label{lem:fermat67}
There is an ambient retraction onto $X$ given by five forms
of degree $67$ over $\Q(\zeta)$.
\end{lemma}
\begin{proof}
We use the three pairs of reflections in
\cite[Example~2.3.4]{Cardoso}. For $c^3=1$ write
$e_{ij}(c)=e_i-ce_j$. For $A=e_{ij}(c)$ let $r_A$ denote the reflection
$(x_i,x_j)\mapsto(c^{-1}x_j,cx_i)$ of \eqref{eq:reflection},
fixing the other coordinates. Direct multiplication gives
$h_3h_2h_1=\sigma$ for the following choices.
\[
 \begin{array}{c|cc}
 i&A_i&B_i\\ \hline
 1&e_{01}(1)&e_{23}(1)\\
 2&e_{02}(1)&e_{13}(\zeta)\\
 3&e_{03}(1)&e_{12}(\zeta^2)
 \end{array}
 \qquad h_i=r_{B_i}r_{A_i}.
\]
We first extend the pair $\{x,h_1x\}$. We then move the second
point through $h_2h_1x$ to $\sigma x$ while keeping the first
point fixed over $X$.

\subsubsection{Extending the pair.}
For a general ambient point $[x]$ put
\[
      p=(x+h_1x)/2,\qquad u=(x-h_1x)/2,\qquad
      T(a,b,c)=\sum_j a_jb_jc_j .
\]
Since $h_1$ preserves $F$ and sends $p+wu$ to $p-wu$, we have
\[
      F(p+wu)=Dw^2-N,\qquad D=3T(p,u,u),\quad N=-F(p).
\]
Here $D-N=F(x)$. The involution $h_1$ interchanges $x_0,x_1$
and $x_2,x_3$ and fixes $x_4$. Thus $D$ is independent of $x_4$
and $D(e_0)=3/4$, so $F$ does not divide $D$.

Work on the chart $x_0=1$ in the local ring of $\PP^4$ at
the generic point of $X$. There $D$ is a unit. In the quadratic
algebra $w^2=N/D$ the two points $[p\pm wu]$ lie on $X$ and are
interchanged by $w\mapsto-w$. Modulo $F$ we have $w^2=1$, so
$[p+wu]$ specializes to $[x]$ at $1$ and to $[h_1x]$ at $-1$.
The two remaining steps should act on these specializations as follows.
\[
 \begin{array}{c|ccc}
        &\text{initial point}&\text{first step}&\text{second step}\\ \hline
   w=1  &x&x&x\\
   w=-1 &h_1x&h_2h_1x&\sigma x
 \end{array}
\]

\Needspace{9\baselineskip}
\subsubsection{Moving the pair.}
For $i=2,3$ the line $A_iB_i$ lies on $X$ since the two centres
have disjoint supports. This lets us move the centre of a secant
involution from $A_i$ to $B_i$. Dividing the secant vector in
\eqref{eq:secant} by three, write $S(a,b)=T(a,b,b)a-T(a,a,b)b$ and set
\[
 \begin{aligned}
 M_i(w,y)&=S\big((1+w)A_i+(1-w)B_i,r_{A_i}y\big),\\
 Y(w)&=M_3\big(w,M_2(w,p+wu)\big).
 \end{aligned}
\]
At $w=1$ the two reflections in $M_i$ cancel. At $w=-1$ their
product is $h_i$. These evaluations are defined at general points
of $X$ since the reflections are automorphisms. Thus $Y(w)$
represents a point of $X$ and specializes over $X$ to
$[Y(1)]=[x]$ and $[Y(-1)]=[\sigma x]$.

\subsubsection{The third point and the degree.}
Return to homogeneous coordinates $x$. Each $M_i$ doubles the
degree in $x$ and sends a degree bound $e$ in $w$ to $2+2e$.
Thus $Y$ is quartic in $x$ and the successive bounds in $w$ are
$1,4,10$. Separating even and odd powers and using $w^2=N/D$ gives
\[
              D^5Y(w)=A+sB,\qquad s=Dw,\qquad s^2=ND .
\]
Indeed, $D^5w^{2j}=D^{5-j}N^j$ for $0\le j\le5$ and
$D^5w^{2j+1}=sD^{4-j}N^j$ for $0\le j\le4$. Since $N,D$ are
cubic, the entries of $A$ and $B$ are forms in $x$ of degrees
$4+5\cdot3=19$ and $4+4\cdot3=16$, respectively.

Since $[Y(1)]$ and $[Y(-1)]$ are distinct over $X$, the vectors
$A,B$ are generically independent. On the line $[aA+bB]$ the
pair $[A\pm sB]$ is cut out by $b^2-ND\,a^2$. This quadratic
divides the restriction of $F$ to the line. Comparing the
coefficients of $b^3$ and $ab^2$ gives
\[
 F(aA+bB)=(b^2-ND\,a^2)\big(F(B)b+3T(A,B,B)a\big).
\]
Applying $\sigma$ to the third point given by the linear factor yields
\[
                    \sigma\big(F(B)A-3T(A,B,B)B\big).
\]
At the generic point of $X$ the chord meets $X$ in three distinct
points, so the vector is nonzero there and represents $[x]$.
Its entries have degree $19+3\cdot16=67$.
\end{proof}

\begin{proof}[Proof of the upper bounds in Proposition~\ref{prop:bounds}]
Lemma~\ref{lem:fermat67} gives the bound $67$ over $\Q(\zeta)$,
since cancellation can only lower the degree. The descent of
Proposition~\ref{prop:cyclotomic} gives $4\cdot67=268$~over~$\Q$.
\end{proof}

\Needspace{8\baselineskip}
For the Klein threefold, the bound $52$ in
Corollary~\ref{cor:boundedlinks} controls only the degree of a
link over the function field of the threefold.

\begin{question}\label{q:degrees}
What is the least degree of an ambient retraction onto the Fermat
threefold over~$\C$? In particular, is the lower bound six in
Proposition~\ref{prop:bounds} attained? What explicit upper bound
can one give for the Klein threefold over~$\C$?
\end{question}

\Needspace{5\baselineskip}
\subsubsection*{Acknowledgements.}
I used OpenAI's ChatGPT as an aid in exploring mathematical
arguments and preparing the manuscript. I also used Anthropic's
Claude to explore mathematical ideas and review earlier drafts.
I take full responsibility for the mathematical content and
the~final~text.

\Needspace{20\baselineskip}
\phantomsection
\addcontentsline{toc}{section}{\protect\numberline{}References}

\bigskip
\noindent\textsc{Nuno Filipe Cardoso}\\[2pt]
\textit{Email address:} \href{mailto:nuno.caardoso@gmail.com}{\texttt{nuno.caardoso@gmail.com}}


\begin{thebibliography}{99}
\small\raggedright\setstretch{1}
\interlinepenalty=10000
\setlength{\parskip}{0.5pt}
\setlength{\itemsep}{0.5pt}
\setlength{\parsep}{0pt}
\bibitem{Adler}
A. Adler,
\emph{On the automorphism group of a certain cubic threefold},
Amer. J. Math. \textbf{100} (1978), 1275--1280.
\href{https://doi.org/10.2307/2373973}{doi:10.2307/2373973}.

\bibitem{AD}
M. Artebani and I. V. Dolgachev,
\emph{The Hesse pencil of plane cubic curves},
Enseign. Math. (2) \textbf{55} (2009), 235--273.
\href{https://doi.org/10.4171/LEM/55-3-3}{doi:10.4171/LEM/55-3-3}.

\bibitem{ACTP}
A. Auel, J.-L. Colliot-Th\'el\`ene, and R. Parimala,
\emph{Universal unramified cohomology of cubic fourfolds containing a plane},
in \emph{Brauer Groups and Obstruction Problems}, Progr. Math.
\textbf{320}, Birkh\"auser, 2017, 29--56.
\href{https://arxiv.org/abs/1310.6705}{arXiv:1310.6705}.

\bibitem{BDZ}
M. Ballard, A. Duncan, and Z. Zhang,
\emph{Equivariant unirationality of cubic threefolds},
preprint (2026), \href{https://arxiv.org/abs/2610.09962}{arXiv:2610.09962}.

\bibitem{BdGF}
T. Beckmann and O. de Gaay Fortman,
\emph{Integral Fourier transforms and the integral Hodge conjecture for one-cycles on abelian varieties},
Compos. Math. \textbf{159} (2023), 1188--1213.
\href{https://doi.org/10.1112/S0010437X23007133}{doi:10.1112/S0010437X23007133}.

\bibitem{Cardoso}
N. F. Cardoso,
\emph{Integral decompositions of the diagonal and retract rationality},
preprint (2026), \url{https://hexagonmath.org/pdf/2612.01202v1}.

\bibitem{Ces}
K. \v{C}esnavi\v{c}ius,
\emph{Kneser--Tits over fields of cohomological dimension $\leq 2$},
with an appendix by A. Bouthier and F. Scavia,
preprint (2026), \href{https://arxiv.org/abs/2611.27803}{arXiv:2611.27803}.

\bibitem{CG}
C. H. Clemens and P. A. Griffiths,
\emph{The intermediate Jacobian of the cubic threefold},
Ann. of Math. (2) \textbf{95} (1972), 281--356.
\href{https://doi.org/10.2307/1970801}{doi:10.2307/1970801}.

\bibitem{CT}
J.-L. Colliot-Th\'el\`ene,
\emph{$\mathrm{CH}_0$-trivialit\'e universelle d'hypersurfaces cubiques presque diagonales},
Algebr. Geom. \textbf{4} (2017), 597--602.
\href{https://doi.org/10.14231/AG-2017-029}{doi:10.14231/AG-2017-029}.

\bibitem{CTcomp}
J.-L. Colliot-Th\'el\`ene,
\emph{Compl\'ement \`a l'article \guillemotleft\,$\mathrm{CH}_0$-trivialit\'e d'hypersurfaces cubiques presque diagonales\,\guillemotright},
\href{https://www.imo.universite-paris-saclay.fr/~jean-louis.colliot-thelene/Compl_partdiag.pdf}{note of 20 September 2017}.

\bibitem{CTfields}
J.-L. Colliot-Th\'el\`ene,
\emph{Non rationalit\'e stable d'hypersurfaces cubiques sur des corps non alg\'ebriquement clos},
in \emph{$K$-Theory}, Hindustan Book Agency, New Delhi, 2018.
\href{https://arxiv.org/abs/1606.06982}{arXiv:1606.06982}.

\bibitem{DR}
A. Duncan and Z. Reichstein,
\emph{Versality of algebraic group actions and rational points on twisted varieties},
J. Algebraic Geom. \textbf{24} (2015), 499--530.
\href{https://arxiv.org/abs/1109.6093}{arXiv:1109.6093}.

\bibitem{EG}
D. Edidin and W. Graham,
\emph{Equivariant intersection theory},
Invent. Math. \textbf{131} (1998), 595--634.
\href{https://arxiv.org/abs/alg-geom/9603008}{arXiv:alg-geom/9603008}.

\bibitem{EGS}
P. Engel, O. de Gaay Fortman, and S. Schreieder,
\emph{Matroids and the integral Hodge conjecture for abelian varieties},
preprint (2025), revised 2026, \href{https://arxiv.org/abs/2507.15704v4}{arXiv:2507.15704v4}.

\bibitem{Fis}
T. Fisher,
\emph{On binary quartics and the Cassels--Tate pairing},
Res. Number Theory \textbf{8} (2022), Paper No.~74.
\href{https://doi.org/10.1007/s40993-022-00376-z}{doi:10.1007/s40993-022-00376-z}.

\bibitem{Ful}
W. Fulton,
\emph{Intersection theory}, second edition,
Ergeb. Math. Grenzgeb. (3) \textbf{2}, Springer, 1998.
\href{https://doi.org/10.1007/978-1-4612-1700-8}{doi:10.1007/978-1-4612-1700-8}.

\bibitem{Gille}
P. Gille,
\emph{Le probl\`eme de Kneser--Tits},
S\'eminaire Bourbaki, Exp.~983, Ast\'erisque \textbf{326} (2009),
\href{https://www.numdam.org/item/AST_2009__326__39_0/}{39--81}.

\bibitem{GilleApprox}
P. Gille,
\emph{Construction de vari\'et\'es de groupes exceptionnels non $k$-rationnelles},
Math. Scand. \textbf{116} (2015), 182--221.
\href{https://doi.org/10.7146/math.scand.a-21160}{doi:10.7146/math.scand.a-21160}.

\bibitem{GL}
V. Gonz\'alez-Aguilera and A. Liendo,
\emph{Automorphisms of prime order of smooth cubic $n$-folds},
Arch. Math. (Basel) \textbf{97} (2011), 25--37.
\href{https://doi.org/10.1007/s00013-011-0247-0}{doi:10.1007/s00013-011-0247-0}.

\bibitem{Hartlieb}
M. Hartlieb,
\emph{Special subvarieties in the locus of intermediate Jacobians of cubic threefolds},
Math. Z. \textbf{310} (2025), Paper No.~52.
\href{https://doi.org/10.1007/s00209-025-03745-3}{doi:10.1007/s00209-025-03745-3}.

\bibitem{HS}
J. Hotchkiss and D. Stapleton,
\emph{Complexes of stable birational invariants},
preprint (2025), \href{https://arxiv.org/abs/2502.21090}{arXiv:2502.21090}.

\bibitem{HuybrechtsCubic}
D. Huybrechts,
\emph{The geometry of cubic hypersurfaces},
Cambridge Stud. Adv. Math. \textbf{206}, Cambridge University Press, 2023.
\href{https://doi.org/10.1017/9781009280020}{doi:10.1017/9781009280020}.

\bibitem{KS}
B. Kahn and R. Sujatha,
\emph{Birational geometry and localisation of categories},
Doc. Math., Extra Volume Merkurjev (2015), 277--334.
\href{https://arxiv.org/abs/0805.3753}{arXiv:0805.3753}.

\bibitem{Kollar}
J. Koll\'ar,
\emph{Unirationality of cubic hypersurfaces},
J. Inst. Math. Jussieu \textbf{1} (2002), 467--476.
\href{https://doi.org/10.1017/S1474748002000117}{doi:10.1017/S1474748002000117}.

\bibitem{KollarSpec}
J. Koll\'ar,
\emph{Specialization of zero cycles},
Publ. Res. Inst. Math. Sci. \textbf{40} (2004), 689--708.
\href{https://doi.org/10.2977/PRIMS/1145475489}{doi:10.2977/PRIMS/1145475489}.

\bibitem{KollarCurves}
J. Koll\'ar, notes by U. Derenthal,
\emph{Looking for rational curves on cubic hypersurfaces},
in \emph{Higher-Dimensional Geometry over Finite Fields}, IOS Press, Amsterdam, 2008, 92--122.
\href{https://arxiv.org/abs/0710.5516}{arXiv:0710.5516}.

\bibitem{KoT}
M. Kontsevich and Y. Tschinkel,
\emph{Specialization of birational types},
Invent. Math. \textbf{217} (2019), 415--432.
\href{https://doi.org/10.1007/s00222-019-00870-9}{doi:10.1007/s00222-019-00870-9}.

\bibitem{KT}
A. Kresch and Y. Tschinkel,
\emph{Linearizability notions in equivariant birational geometry},
preprint (2026), \href{https://arxiv.org/abs/2606.10965v1}{arXiv:2606.10965v1}.

\bibitem{Madore}
D. A. Madore,
\emph{\'Equivalence rationnelle sur les hypersurfaces cubiques de mauvaise r\'eduction},
J. Number Theory \textbf{128} (2008), 926--944.
\href{https://doi.org/10.1016/j.jnt.2007.03.009}{doi:10.1016/j.jnt.2007.03.009}.

\bibitem{Manin}
Yu. I. Manin,
\emph{Cubic forms. Algebra, geometry, arithmetic}, second edition,
North-Holland Math. Library \textbf{4}, North-Holland, Amsterdam, 1986.

\bibitem{RY}
Z. Reichstein and B. Youssin,
\emph{Essential dimensions of algebraic groups and a resolution theorem for $G$-varieties},
with an appendix by J. Koll\'ar and E. Szab\'o,
Canad. J. Math. \textbf{52} (2000), 1018--1056.
\href{https://doi.org/10.4153/CJM-2000-043-5}{doi:10.4153/CJM-2000-043-5}.

\bibitem{Rou}
X. Roulleau,
\emph{The Fano surface of the Klein cubic threefold},
J. Math. Kyoto Univ. \textbf{49} (2009), 113--129.
\href{https://arxiv.org/abs/1001.4853}{arXiv:1001.4853}.

\bibitem{Sawant}
A. Sawant,
\emph{Retract rationality, $R$-equivalence and weak approximation in semisimple simply connected groups},
preprint (2026), \href{https://arxiv.org/abs/2612.19010}{arXiv:2612.19010}.

\bibitem{SchSurvey}
S. Schreieder,
\emph{Unramified cohomology, algebraic cycles and rationality},
in \emph{Rationality of Varieties}, Progr. Math. \textbf{342}, Birkh\"auser, 2021, 345--388.
\href{https://arxiv.org/abs/2106.01057}{arXiv:2106.01057}.

\bibitem{SchNorm}
S. Schreieder,
\emph{Geometric retract rationality of norm varieties},
Math. Res. Lett. \textbf{31} (2024), 1189--1196.
\href{https://arxiv.org/abs/2302.01598}{arXiv:2302.01598}.

\bibitem{SD}
H. P. F. Swinnerton-Dyer,
\emph{Universal equivalence for cubic surfaces over finite and local fields},
Symposia Mathematica \textbf{24}, Academic Press, London, 1981, 111--143.

\bibitem{TZ}
Y. Tschinkel and Z. Zhang,
\emph{Universal torsors over quartic del Pezzo surfaces and stable rationality},
preprint (2026), \href{https://arxiv.org/abs/2608.20029v2}{arXiv:2608.20029v2}.

\bibitem{Voisin}
C. Voisin,
\emph{On the universal $\mathrm{CH}_0$ group of cubic hypersurfaces},
J. Eur. Math. Soc. \textbf{19} (2017), 1619--1653.
\href{https://doi.org/10.4171/JEMS/702}{doi:10.4171/JEMS/702}.

\bibitem{Wittenberg}
O. Wittenberg,
\emph{Park City lecture notes: Around the inverse Galois problem},
preprint (2023), \href{https://arxiv.org/abs/2302.13719}{arXiv:2302.13719}.

\end{thebibliography}
\end{document}